\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.94in,headheight=15pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{24,53,84}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
  pdftitle={Extremal sums over primitive and k-primitive sets},pdfauthor={Yan Kaled},
  pdfsubject={Number theory and extremal combinatorics},bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lo}{P^-}
\newcommand{\hi}{P^+}
\newcommand{\vp}{\nu_p}

\newcommand{\hs}{h_*}

\newcommand{\wt}{w_{s,h}}
\newcommand{\ww}{W_{s,h}}
\newcommand{\PiS}{\Pi(s,h)}
\newcommand{\CS}{C(s,h)}
\newcommand{\PP}{\mathcal P}
\newcommand{\Prb}{\mathbf P}
\newcommand{\E}{\mathbf E}
\newcommand{\ch}{\mathcal C}
\newcommand{\HH}{h_*}
\newcommand{\dint}{\,dt}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\dd}{\,dt}
\newcommand{\ep}{\varepsilon}
\newcommand{\Om}{\Omega}
\newcommand{\cC}{\mathcal R}
\newcommand{\cL}{\mathcal L}

\newcommand{\R}{\mathbb R}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Extremal sums over\par}
\vspace{3pt}
{\LARGE\bfseries primitive and $\boldsymbol{k}$-primitive sets\par}
\vspace{8pt}
{\large Yan Kaled\par}
\vspace{3pt}
{\small Independent Researcher \enspace$\cdot$\enspace 30 December 2026\par}
\end{center}
\begin{abstract}
We determine when the primes maximize the sum of
$n^{-s}/(\log n+h)$ through every cutoff, for each $h\ge0$.
For $k$-primitive sets with $k\ge2$ the answer is $s\ge1/k$, whether
or not the forbidden products allow repetitions. For ordinary primitive
sets and $s>1$ every maximizer is a whole layer of integers with a fixed
number of prime factors, counted with multiplicity. We give a finite rule
for the winning layers. As $s$ decreases to one, a nonconstant periodic
factor governs the shift at which the primes cease to win. At $s=1$
the supremum is the larger of one and the prime sum. We determine
when it is attained, prove sharp stability and find two sharp correction
terms for sets of large integers.
\end{abstract}

\section{The prime comparison}\label{intro}
For an integer $k\ge1$, a set $A\subseteq\{2,3,\ldots\}$ is \emph{$k$-primitive}
if no member divides a product of one to $k$ distinct other members.
For \emph{strong} $k$-primitivity the forbidden products may repeat factors.
At $k=1$ both definitions give the usual primitive sets.

Let $\PP$ be the set of primes. For $s\in\R$, $h\ge0$ and $n\ge2$, write
\[
 \wt(n)=\frac{n^{-s}}{\log n+h},\qquad
 \ww(A)=\sum_{n\in A}\wt(n),\qquad \PiS=\ww(\PP).
\]
All logarithms are natural. Say the \emph{prime comparison} holds if
\begin{equation}\label{cut}
  \ww(A\cap[2,x])\le\ww(\PP\cap[2,x])
  \qquad(x\ge2)
\end{equation}
for all $A$ in the class. This covers divergent prime sums as well.

Let $\Om(n)$ count prime factors with multiplicity and put
$\cL_j=\{n\ge1:\Om(n)=j\}$. Each layer with $j\ge1$ is primitive.
The first two are the primes and the semiprimes, including squares.
Put $P_j(t)=\sum_{n\in\cL_j}n^{-t}$ for $t>1$. The limiting
crossing of Lichtman \cite{LT} and the power threshold of Banks
and Martin \cite{bm} satisfy
\[
  \Pi(1,\hs)=1,\qquad P_2(\tau)=P_1(\tau),\qquad
  \hs=0.803\ldots,\quad 1.140<\tau<1.141.
\]

\begin{theorem}[Prime comparison]\label{family}
For either class, \eqref{cut} holds exactly as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Class and exponent & Permitted shifts $h\ge0$\\
\midrule
$k\ge2$ & All if $s\ge1/k$, none otherwise\\
$k=1,\quad s<1$ & None\\
$k=1,\quad s=1$ & $0\le h\le\hs$\\
$k=1,\quad 1<s<\tau$ & $0\le h\le H(s)$\\
$k=1,\quad s\ge\tau$ & All\\
\bottomrule
\end{tabular}
\end{center}
The function $H$ increases strictly and continuously from $\hs$ to infinity.
For every permitted pair $(s,h)$, equality in \eqref{cut} holds if and only if
the two truncations are identical.
\end{theorem}

\noindent
An infinite tie can therefore coexist with strict inequalities at
every cutoff where the sets differ. For example,
$18.37<H(1.10)<18.38$. At exponent $1.10$ only the primes maximize
the full sum at shift $18$, only the semiprimes at shift $19$, and precisely
these two sets at the transition.

\begin{theorem}[Whole layers]\label{main}
For $s>1$ and $h\ge0$,
\[
 \max_{A\ {\rm primitive}}\ww(A)=
   \max_{1\le j\le J(s)}\ww(\cL_j),\qquad
 J(s)=\min\{j\ge1:P_{j+1}(s)\le P_j(s)\}.
\]
Every maximizing set is a whole layer. Even when several layers tie,
no set mixing layers attains the maximum.
\end{theorem}

For $1<s<\tau$ the threshold $H(s)$ is the first shift at which a
composite layer ties the primes. Only the ranks from $2$ through $J(s)$
need be tested. As $s\downarrow1$ the tying ranks tend to infinity.
Theorem~\ref{endpointthm} locates them to bounded error and gives the
periodic leading term of $H(s)-\hs$.

Two different phenomena occur at the other exponents. For $k\ge2$ the
critical exponent stays fixed as $h$ varies. The key inequality at
$1/k$ compares a finite set to its own prime divisors
(Theorem~\ref{ksupport}). For ordinary primitive sets at $s=1$,
the supremum above $\hs$ is one and no set attains it
(Theorem~\ref{thm}). We determine the best stability constant near
$\hs$ and the sharp corrections to the summand on sets with large minimum
(Theorems~\ref{best}, \ref{thm:main} and \ref{thm:next}).

\paragraph{How the problems fit together.}
At $s=1$ the weight gives the translated Erd\H{o}s sum. For each fixed
cutoff, multiplying by $h$ and letting $h\to\infty$ gives the power
weight $n^{-s}$. Section~\ref{prelim} reduces both comparisons to the
prime divisors of a finite set.

Earlier versions of the translated-sum and critical-exponent results
appeared on 13 and 22 December 2026, respectively \cite{far,kp}.
Sections~\ref{sec:k}--\ref{sec:stability} and \ref{sec:minimum}--\ref{sec:next}
include their proofs. Sections~\ref{sec:bound}--\ref{endpoint} classify all
maximizers for ordinary primitive sets when $s>1$ and determine the
asymptotic behavior of the transition curve.

\section{Prime support and a lower construction}\label{prelim}
Write $\supp(B)$ for the set of primes dividing at least one member of $B$.
Condition \eqref{cut} is equivalent to
\begin{equation}\label{support}
 \ww(B)\le\ww(\supp(B))\quad\text{for every finite $k$-primitive $B$}.
\end{equation}
Indeed apply \eqref{support} to $A\cap[2,x]$ to obtain \eqref{cut}. Conversely, adjoin to $B$ all primes
up to $x\ge\max B$ outside $\supp(B)$ and cancel them. Each new prime is coprime to
all other members. This also works with repetitions.
When $s\ge1$, the prime series converges by partial summation. If \eqref{cut}
holds, taking limits proves global maximality of the primes. Conversely, a finite
violation of \eqref{support} persists on adjoining \emph{all} unused primes.

\begin{lemma}[Transfer]\label{transfer}
If a positive weight satisfies the prime cutoff comparison, multiplying it by a
positive nonincreasing function preserves the comparison. For a strictly
decreasing multiplier the comparison is strict at each cutoff where the two
truncations differ. Strictness persists in the limit if the new prime sum converges.
\end{lemma}
\begin{proof}
Write $D(j)$ for the original prime sum minus the competing sum through $j$.
For multiplier $r$, the new difference through $N$ is
$r(N)D(N)+\sum_{j=2}^{N-1}D(j)(r(j)-r(j+1))$.
At the first difference of the sets, $D(j)>0$.
\end{proof}

\subsection{Failure below the critical exponent}\label{lower}
We use integer affine functions in the lower construction of
Chan, Lichtman and Pomerance \cite[\S1]{clp}, in place of the
finite-field polynomials of Pach and S\'andor \cite[Lemma 11 and Theorem 7]{ps}.
For any $k\ge1$ take $D=(k+1)^2$ and $m=\lfloor cN/\log N\rfloor$ with
$c>0$ sufficiently small. By the prime number theorem choose $Dm$ different
primes $p_{i,j}$ in $[N,2N]$, indexed by $0\le i\le k$, $0\le j<(k+1)m$.
Use the $m^2$ products
\[
 t_{u,v}=\prod_{i=0}^k p_{i,u+iv},\qquad 0\le u,v<m .
\]
Two distinct affine functions agree in at most one position. Each member
therefore shares at most one prime with any other, so even $k$ witnesses
with repetitions cannot cover it. For fixed $s,h,k$ the ratio in \eqref{support},
left to right, is
\[
 \gg_{s,h,k} \frac{m^2 N^{-(k+1)s}/\log N}{m N^{-s}/\log N}
 \gg_{s,h,k} N^{1-ks}/\log N.
\]
This tends to infinity for $s<1/k$, even for negative $s$.

Dropping the logarithmic denominators gives the same lower bound for the
ratio for pure powers $n^{-s}$. The support equivalence above applies
to either weight.

\section{Critical exponents for products}\label{sec:k}
The obstruction in Section~\ref{lower} is sharp for every $k\ge2$.
We first prove the endpoint estimate with the precise equality condition.
In this section $k$ counts the factors permitted in a forbidden product.

Chan, Lichtman and Pomerance \cite{two,clp} asked for which real exponents $\lambda$ the inequality
\begin{equation}\label{powercut}
  \sum_{\substack{t\in T\\t\le x}} t^{-\lambda}
  \ \le\ \sum_{\substack{p\le x\\p\ {\rm prime}}}p^{-\lambda}
  \qquad(x\ge2)
\end{equation}
holds for every $k$-primitive set $T$. Let $\tau_k$ be the infimum of these exponents and let $\tau_k^{(\mathrm{s})}$ denote the analogous infimum for strongly $k$-primitive sets. We determine the exact threshold for every $k\ge2$.

\begin{theorem}\label{ksupport}
Let $k\ge2$ be an integer. For every finite $k$-primitive set $T$,
\begin{equation}\label{ksupporteq}
 \sum_{t\in T} t^{-1/k}\ \le\ \sum_{p\in\supp(T)}p^{-1/k}.
\end{equation}
Equality holds if and only if every member of $T$ is prime.
\end{theorem}

\begin{corollary}\label{sharp}
For each integer $k\ge2$, inequality \eqref{powercut} holds for every $k$-primitive set and every $x\ge2$ if and only if $\lambda\ge1/k$. The equivalence also holds for strongly $k$-primitive sets. In particular,
\[
 \tau_k^{(\mathrm{s})}=\tau_k=1/k.
\]
\end{corollary}

\subsection{Previous results}
Chan, Lichtman and Pomerance \cite[Theorem 3]{two} proved $1/2\le\tau_2\le0.7983$. They asked for its exact value in \cite[\S1]{clp}. For the general case, writing $p_k$ for the $k$th prime, they proved
\[
 \frac1k\le\tau_k^{(\mathrm{s})}\le\tau_k\le \frac{1.5}{\log p_k},
 \qquad \tau_k^{(\mathrm{s})}\le\frac{3\log k}{k}
\]
and asked to narrow the gap \cite[Theorems 2 and 4]{clp}. Corollary~\ref{sharp} closes this gap. Badalov \cite{bad} proved \eqref{ksupporteq} with its equality case for $k=2$ when each member has at most four prime factors counted with multiplicity. Theorem~\ref{ksupport} imposes no restriction on the number of prime factors. The least common multiple variant in \cite[\S1.1]{clp} is a separate question.

\subsection{The role of distinctness}
To bound the contribution of $t$ one would like to split its prime factors into $k$ groups of comparable product. If every group product divides another member, those members might cover $t$ only with repetitions. For example, $\{4,5,6\}$ is 2-primitive even though both copies of $2$ in $4$ divide $6$ \cite[\S1.1]{clp}.

We use the greedy grouping of Pach and S\'andor \cite[proof of Theorem 1]{ps}, but select just one group at a time. When another member covers that group, we remove everything it covers and regroup the remaining factors. We use each such member, called a \emph{witness}, at most once. The final group product $d_t$ may still divide an earlier witness. In that event the original member has strictly higher multiplicity at every prime of $d_t$ than the witness has. This gives an antichain of divisors on each fixed prime support, which suffices for the weighted estimate when $k\ge3$. For $k=2$ there can be at most one earlier witness, allowing a separate estimate.

The argument needs $d_t$ to be composite. We first remove the configurations that could give a prime as the final group product, keeping track of the number of witnesses still available for each member. This step refines the removal of multiples of a prime in \cite[\S3]{two}.

For $n>1$ let $\lo(n)$ and $\hi(n)$ denote its least and greatest prime factors. Write $\vp(n)$ for the exponent of $p$ in $n$.
\subsection{Removing primes with a dominant exponent}
Fix $k\ge2$, put $\alpha=1/k$, $\beta=1-\alpha$, and give each supporting prime $p$ a budget $p^{-\alpha}$. Define
\[
 c_2=\frac25,\qquad c_p=\frac5{4p}\quad(p\ge3).
\]
We use two elementary estimates. For $0\le s\le k-1$,
\begin{equation}\label{budget}
 p^{-(s+1)/k}+\frac{s}{k}c_p\le p^{-1/k},
\end{equation}
strictly if $s>0$. The left side of \eqref{budget} is convex in $s$, so it suffices to check the endpoints. At $s=k-1$ we need $p^\beta-1>\beta p c_p$. By convexity in the exponent,
\[
 p^\beta-1\ge 2\beta(\sqrt p-1)>\beta p c_p,
\]
since $\beta\ge1/2$ and $2(\sqrt p-1)>p c_p$ at $2$ and for all $p\ge3$.

For a set $D$ of $m\le k$ distinct prime divisors of $t$, let $n$ be the result of removing \emph{all} copies of these primes from $t$, and put $h=k-m$. Then
\begin{equation}\label{row}
 t^{-1/k}\le \frac1k\sum_{p\in D}c_p+
 \begin{cases} n^{-1/h}&h>0,\\0&h=0.\end{cases}
\end{equation}
Indeed, take the $m$ numbers $c_p$ and, if $h>0$, another $h$ copies of $(k/h)n^{-1/h}$. Their product is at least $1/t$. To see this, the factors $pc_p$ are $4/5$ at $2$ and $5/4$ elsewhere. Their product is at least one unless $D=\{2\}$, when $(k/h)^h\ge2$ compensates. When $h=0$, there are $k$ distinct primes and $t\ge\prod_{p\in D}p$. Now apply AM--GM.

\subsection*{Removal procedure}
Keep the original members as indices, so that two equal intermediate values would still be distinguished. For each index $t$, the set $D_t$ records the primes stripped from $t$, the value $n_t$ is the remaining part, and $h_t=k-|D_t|$ counts the available witnesses. Each active $t$ starts with $D_t=\varnothing$, $n_t=t$, $h_t=k$. Whenever $h_t=0$, retire $t$ with no remaining cost by \eqref{row}. Otherwise, if some active $t$ and some prime $p\mid n_t$ satisfy
\begin{equation}\label{dom}
 \vp(n_t)>\sum_{u\ne t}\vp(n_u),\qquad
 s=\#\{u\ne t:p\mid n_u\}\le k-1
\end{equation}
among the active indices, retire $t$ as the owner of $p$. For each of those $s$ other indices $u$, add $p$ to $D_u$, strip all copies of $p$ from $n_u$, and reduce $h_u$ by one. Repeat until neither operation applies. Give the retirement of indices with $h_t=0$ priority, so that the update never makes $h_u$ negative.

Each operation removes an index, so the procedure terminates. The prime $p$ disappears permanently. By \eqref{row}, it suffices to pay $n_t^{-1/h_t}$ for its owner and $c_p/k$ for each of the $s$ affected indices. Since $p^{s+1}\mid n_t$ and $h_t\le k$, \eqref{budget} covers the total. Earlier charges in \eqref{row} remain paid by earlier primes.

\subsection{A divisor for each surviving member}
Let $I$ be the surviving indices. Each $t\in I$ has $1\le h_t\le k$ and
\begin{equation}\label{invariant}
 n_t\nmid\prod_{u\in U} n_u
 \qquad(U\subseteq I\setminus\{t\},\ |U|\le h_t).
\end{equation}
Indeed each stripped prime power of $t$ divides its original owner by \eqref{dom}. These $k-h_t$ owners are distinct retired indices. Adding them to $U$ would cover the original $t$ with at most $k$ distinct other members. The empty product in \eqref{invariant} shows $n_t>1$.

\begin{lemma}\label{lab}
For each $t\in I$ there is a composite divisor $d_t\mid n_t$ satisfying
\begin{equation}\label{wt}
 n_t^{-1/h_t}\le \frac{\lo(d_t)^\beta}{d_t}.
\end{equation}
If $d_t\mid n_u$ for another $u\in I$, then $\vp(n_t)>\vp(n_u)$ for every prime $p\mid d_t$.
\end{lemma}
\begin{proof}
Fix $t$, write $h=h_t$, and start with $U=\varnothing$. After choosing $|U|$ distinct witnesses in $I\setminus\{t\}$, put
\[
 \ell=h-|U|,\qquad R=\frac{n_t}{\gcd(n_t,\prod_{u\in U}n_u)}.
\]
We maintain $\ell\ge1$ and $1<R\le n_t^{\ell/h}$. Split the prime copies of $R$ in decreasing order among $\ell$ groups, initially of product one. Place each copy in a group of least current product. Take a group of largest final product $d$, and let $q=\lo(d)$. Just before its last copy was placed its product was $d/q$. Every other group ends with product at least $d/q$. Thus
\[
 R^{1/\ell}\le d,\qquad d^\ell\le Rq^{\ell-1}.
\]
If $d\mid n_u$ for some unused $u\ne t$, add $u$ to $U$. The new residual is $R/\gcd(R,n_u)$, as one sees prime by prime. It is at most $R/d\le R^{1-1/\ell}\le n_t^{(\ell-1)/h}$. It exceeds one by \eqref{invariant}, so this step cannot occur at $\ell=1$.

At termination put $d_t=d$. Then $d\le n_t^{1/h}q^{1-1/\ell}\le n_t^{1/h}q^\beta$. Every other index $u$ for which $d\mid n_u$ belongs to $U$. Since $d\mid R$, for each prime $p\mid d$ we have $\vp(n_t)>\sum_{u\in U}\vp(n_u)$. If $d=p$ is prime, this sum includes every other holder of $p$, and there are at most $h-1\le k-1$ of them. This contradicts termination of the removal procedure.
\end{proof}

Call $d_t$ the label of $t$. Suppose $t\ne u$, $d_t\mid d_u$ and the labels have the same prime support. Since $d_t\mid n_u$, Lemma~\ref{lab} gives $\vp(n_t)>\vp(n_u)\ge\vp(d_u)$ for every $p\mid d_u$. Hence $d_u\mid n_t$, and the lemma with $u,t$ interchanged gives the opposite strict inequalities. Thus the labels are distinct and form a divisibility antichain on each fixed support.

\subsection{A bound for antichains on each support}
\begin{lemma}\label{ac}
Let $p$ be prime, $\beta\ge2/3$, and $E$ a finite set of integers $e>1$ with $\hi(e)\le p$. Suppose that among members with identical sets of prime divisors no two distinct members divide one another. Then
\[
 \sum_{e\in E}\frac{\lo(e)^\beta}{e}<p^\beta .
\]
\end{lemma}
\begin{proof}
Divide by $p^\beta$. Each term decreases weakly with $\beta$, so take $\beta=2/3$. For each prime $q\le p$ at most one pure power of $q$ occurs. For a member with two or more prime divisors write $e=q^a r^b m$, where $q<r$ are its two least distinct primes and all primes of $m$ exceed $r$. At fixed $q,r,m$ the sum of $q^{1-a}r^{1-b}$ is at most one. Indeed the integers $q^{a-1}r^{b-1}$ form an antichain. If it contains one it is a singleton. Otherwise partition by divisibility by $q$, divide that part by $q$ and the rest by $r$, and induct on the maximum of the antichain. Division by the same prime preserves incomparability in each part. The reciprocal sum is at most $1/q+1/r\le1$.

Summing freely over $m$ now bounds the original sum by $F(p)=S(p)+B(p)$ with all indices prime, where
\[
 S(p)=\sum_{q\le p}q^{-1/3},\qquad
 B(p)=\sum_{q<r\le p}\frac{q^{-1/3}}{r}
        \prod_{r<s\le p}\frac{s}{s-1}.
\]
If $v$ precedes $p$, then $B(p)=pB(v)/(p-1)+S(v)/p$. Starting with $B(2)=0$ gives the following rational bounds. Each entry in the second row can be checked by cubing. The third uses those bounds without intermediate rounding.
\[
\begin{array}{c|cccc}
 p&2&3&5&7\\ \hline
 1000p^{-1/3}<&794&694&585&523\\
 1000F(p)\le&794&1753&2702&3626
\end{array}
\]
In each case $F(p)<p^{2/3}$. We proceed by induction over primes $p\ge11$. The recurrence and $S(p)=S(v)+p^{-1/3}$ give
$F(p)\le pF(v)/(p-1)+p^{-1/3}$. Write $x=1/p$. If $v\le p-4$, concavity gives
\[
 \frac{F(p)}{p^{2/3}}<\frac{1-8x/3}{1-x}+x<1.
\]
Otherwise $v=p-2$ and the prime preceding $v$ is at most $p-6$, since one of $p,p-2,p-4$ is divisible by three. Two applications of the recurrence bound and the induction hypothesis give
\[
 \frac{F(p)}{p^{2/3}}<
 \frac{(1-6x)^{2/3}(1-2x)}{(1-x)(1-3x)}
 +\frac{x(1-2x)^{-1/3}}{1-x}+x .
\]
Use $(1-6x)^{2/3}\le1-4x$ and $(1-2x)^{-1/3}\le1/(1-x)$, the latter from $(1-x)^3\le1-2x$. After multiplying by $(1-x)(1-3x)$, the first two terms together are at most $(1-4x)(1-2x)+x(1-2x)=1-5x+6x^2$ since $(1-3x)/(1-x)\le1-2x$. This is less than $(1-x)^2(1-3x)$ for $0<x<1/3$.
\end{proof}

\subsection{Summing the remaining costs}
For each remaining supporting prime $p$ consider $I_p=\{t\in I:\hi(d_t)=p\}$. We will show
\begin{equation}\label{center}
 \sum_{t\in I_p}n_t^{-1/h_t}<p^{-1/k}.
\end{equation}
For $k\ge3$, take $E=\{d_t/p:t\in I_p\}$. Each quotient exceeds one since $d_t$ is composite. Distinct labels give distinct quotients. If two quotients have the same support then so do their labels. Comparability of the quotients would imply comparability of the labels. Removing a largest prime leaves the least prime unchanged. Lemmas~\ref{lab} and~\ref{ac} therefore bound the left side by
\[
 \frac1p\sum_{e\in E}\frac{\lo(e)^\beta}{e}<p^{\beta-1}.
\]

\subsection*{The case \texorpdfstring{$k=2$}{k = 2}}
Here put $W(e)=\max\{2,\sqrt{\lo(e)}\}/e$. For any finite divisibility antichain $E$ of integers $e>1$ with $\hi(e)\le p$ we have
\begin{equation}\label{twoineq}
 \sum_{e\in E}W(e)<\sqrt p.
\end{equation}
Induct on the prime $p$ and then on the largest element, with the empty set immediate. For $p=2$ at most one power of two occurs and its weight is at most one. Otherwise the multiples of $p$ contribute at most $\max\{2,\sqrt p\}/p$. Indeed if $p$ occurs it is the only multiple. If it does not, divide all multiples by $p$ and use the inner induction and $W(pe)\le W(e)/p$. The total at $p=3$ is at most $1+2/3<\sqrt3$. At $p\ge5$ it is at most $\sqrt{p-2}+1/\sqrt p<\sqrt p$.

We now return to $I_p$. Take the divisibility-minimal labels $d$ among those indexed by $I_p$. For each such $d=d_t$ sum the costs of all indices $u\in I_p$ with $d\mid d_u$. If only $t$ is counted, the sum is at most $W(d)$ by Lemma~\ref{lab}. Otherwise another holder of $d$ was used in constructing $d_t$, and only one is possible since $|U|\le h_t-1\le1$. Thus $h_t=2$. For that other holder $u$, the divisibility $d\mid R$ in the construction gives $d^2\mid n_t$, since $d\mid n_u$ as well. The cost of $t$ is at most $1/d$. Write $d_u=bd$ with $b>1$. The cost of $u$ is at most $\sqrt{\lo(d_u)}/(bd)\le1/(\sqrt b\,d)$. Together they cost less than $2/d\le W(d)$.

Every label is divisible by a minimal one, so each index is counted at least once. If $M$ is the set of minimal labels, then $\{d/p:d\in M\}$ is an antichain of integers greater than one. Since $W(d)=W(d/p)/p$ for $d\in M$, we obtain
\[
 \sum_{t\in I_p}n_t^{-1/h_t}\le\sum_{d\in M}W(d)
 =\frac1p\sum_{d\in M}W(d/p)<\frac1{\sqrt p}
\]
by \eqref{twoineq}.

\begin{proof}[Proof of Theorem~\ref{ksupport}]
Sum \eqref{row} over the original indices. Each removed prime pays at most its budget by \eqref{budget}, and \eqref{center} handles all survivors. The inequality is strict if any index survives or any removal has $s>0$. Otherwise no stripping occurred, and each member $t$ is paid by its own prime $p\mid t$, strictly unless $t=p$. Sets of primes give equality. \end{proof}

\begin{proof}[Proof of Corollary~\ref{sharp} and the product case of Theorem~\ref{family}]
Apply Theorem~\ref{ksupport} to each finite truncation. All its
supporting primes are at most the cutoff, so \eqref{powercut} holds at $1/k$.
For $\lambda>1/k$ apply Lemma~\ref{transfer} with multiplier
$n^{-(\lambda-1/k)}$. For \eqref{cut} and $s\ge1/k$ use the strictly
decreasing multiplier $n^{-(s-1/k)}/(\log n+h)$. This proves the strict
comparison whenever the truncations differ. It also proves that the
primes are the unique global maximizer for $s\ge1$ in both classes
when $k\ge2$. Section~\ref{lower} gives the converse in each case.
\end{proof}

\section{The translated sum at exponent one}\label{sec:farhi}
For the rest of the paper we study ordinary primitive sets. The letters
$j$ and $k$ will now denote ranks. We first treat $s=1$, where an
extremizing sequence can lose all its mass in the limit. Set
\[
 w_h(n)=\frac{1}{n(\log n+h)},\qquad
 F_h(A)=\sum_{n\in A}w_h(n),\qquad
 M(h)=\sup_{A\ {\rm primitive}} F_h(A).
\]
Thus $F_h(A)=W_{1,h}(A)$. Erd\H{o}s \cite{E} proved $M(0)<\infty$.
Lichtman \cite{LP} proved the Erd\H{o}s conjecture $M(0)=F_0(\PP)$.

\subsection{Translation} Farhi \cite[arXiv v2, p.~10]{F} asked for the structure and left endpoint of
$I=\{h\ge0:M(h)>F_h(\PP)\}$. He also conjectured that for each $h\ge0$
a maximizing set exists among the layers $\cL_k$. Farhi proved $[363,\infty)\subset I$.
Laib, Derbal and Mechik \cite{LDM} reduced this threshold to $81$.
Lichtman \cite[arXiv v2, Theorem~1]{LT} identified both the exact crossing for
semiprimes and the limiting crossing for high layers. See also Laib
\cite{Laib} for comparisons with individual layers. The limiting
crossing $h_\infty$ of \cite{LT}, denoted here by $\HH$, is defined by
\begin{equation}\label{cross}
 F_{\HH}(\PP)=1 .
\end{equation}
Continuity follows by domination by the convergent prime sum at zero.
Strict decrease gives uniqueness. Lemma~\ref{bracket2} proves
$0.78<\HH<0.90$. The decimal in the introduction comes from the
corrected version \cite[arXiv v2]{LT}, which replaces the value
$0.277\ldots$ printed in \cite[p.~410]{LT}.

\begin{theorem}\label{thm}
For every $h\ge0$,
\[
 M(h)=\max\{F_h(\PP),1\}.
\]
For $0\le h\le\HH$ the primes are the unique maximizer.
For $h>\HH$ the supremum is not attained.
Consequently $I=(\HH,\infty)$, and Farhi's Conjecture~3.6 fails for
every $h$ in this interval.
\end{theorem}

The lower bound $M(h)\ge1$ follows from $F_0(\cL_k)\to1$
\cite[Theorem~2]{GLW}, since each member of $\cL_k$ is at least
$2^k$. In fact, the asymptotic in \cite[Theorem~2]{GLW} gives
$F_0(\cL_k)<1$ for all sufficiently large $k$. Since the finitely
many remaining layers have sums tending to zero as $h\to\infty$,
this already rules out Farhi's conjecture for sufficiently large $h$.
For fixed $h>\HH$ and large $k$ the comparison is
$F_h(\PP)<F_h(\cL_k)<1$.
The upper bound for sets mixing different layers is the substance
of Theorem~\ref{thm}. Theorem~\ref{best} gives the optimal stability
constant near $\HH$ in terms of the same prime sum.

Alexeev et al.~\cite[Sections 10.1 and 10.2]{A} describe a flow on the
divisibility order and a coupling of the laws proportional to $n^{-1-t}$
as $t$ decreases to zero. Their paper credits GPT-5.4 Pro with the
initial von Mangoldt chain method. We use the freedom to change both
the coupling and the one-dimensional laws. For the translation problem
we couple all levels of a prime exponent by a single uniform variable.
Each jump then adds just one prime factor. We change the rate at $2$
and reorder the first two factors on certain paths to obtain the
exact required distribution at the primes.

\subsection{A chain with prescribed prime probabilities}\label{firstsec}
A \emph{saturated chain} here starts at $1$ and multiplies by one
prime at each step. Let $P$ denote its first prime.
\begin{proposition}\label{chain}
There is a random infinite saturated chain $\ch$ with
\begin{align}
 \Prb(P=p)&=w_{\HH}(p) &&(p\in\PP),\label{first}\\
 \Prb(n\in\ch)&>w_{0.78}(n) &&(n\ {\rm composite}).\label{composite}
\end{align}
Every ordered pair of primes has positive probability of being
the first two multipliers.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm} from Proposition~\ref{chain}]
A chain meets $A$ at most once. At $h=\HH$, summing the visit
probabilities gives the upper bound $1$, strictly if $A$ contains a
composite. For $0\le h<\HH$ let $R_h(u)=(\log u+\HH)/(\log u+h)$,
a decreasing function for $u>1$. On a path meeting $A$ at $n$,
$P\mid n$ and $R_h(n)\le R_h(P)$. Thus
\[
 F_h(A)\le\sum_{n\in A} R_h(n)\Prb(n\in\ch)
       \le \E R_h(P)=F_h(\PP).
\]
The first inequality is strict if $A$ contains any composite.
A proper subset of the primes loses positive weight. Finally for
$h>\HH$ every nonempty $A$ satisfies $F_h(A)<F_{\HH}(A)\le1$.
The layer limit gives the asserted supremum.
\end{proof}

The same proposition has a consequence for primitive sets avoiding the first
few layers. For any fixed integer $j\ge2$ and any $h\ge0.78$, the
supremum of $F_h$ subject to $\Omega(n)\ge j$ for all $n\in A$
is $1$ and is not attained. Indeed, \eqref{composite} gives strict
inequality for any such nonempty set, and the layers give the limit.

\subsubsection*{The chain before reordering}

Use independent uniform random variables $U_p$ on $(0,1)$.
For $t>0$ put
\[
 x=e^{-t},\qquad q_2(t)=x/2,\qquad q_p(t)=p^{-1-t}\quad(p\ge3),
 \qquad E_p(t)=\max\{j\ge0:U_p\le q_p(t)^j\}.
\]
Read $N(t)=\prod_p p^{E_p(t)}$ as $t$ decreases from infinity to zero.
For each $\epsilon>0$ the expected total number of jumps with
$t\ge\epsilon$ is $\sum_p q_p(\epsilon)/(1-q_p(\epsilon))<\infty$.
The jump times for a single prime are distinct, and independence and
continuity exclude ties between primes almost surely. The chain begins
at $1$. Infinitely many events $U_p<1/p$ occur almost surely, by
independence and the divergence of $\sum_p1/p$. Thus the process
defines a random infinite saturated chain $\ch_0$.

Write
\[
 Z(t)=\sum_{m\ {\rm odd}}m^{-1-t},\qquad W_1(t)=1/Z(t).
\]
For $n=2^r m$ with $m$ odd, put $L=\log m$, $s=L+r$. The Euler
product gives
\[
 \Prb(N(t)=n)=n^{-1}e^{-st}(1-x/2)W_1(t).
\]
For $p^j\Vert n$, $j\ge1$, a jump into exponent $j$ has time
density $-(q_p^j)'$, of total mass $p^{-j}$, whereas the state probability for that exponent is
$q_p^j(1-q_p)$. Multiply the density by the probabilities of all other
required exponents and sum over $p\mid n$. Each $n>1$ has at most
one entrance. We obtain
\begin{equation}\label{entrance}
 n\Prb(n\in\ch_0)=\int_0^\infty e^{-st}W_1(t)
       \left[r+(1-x/2)\sum_{p^j\Vert m}\frac{j\log p}{1-p^{-1-t}}\right]\dint .
\end{equation}
No independence of successive jumps at the same prime is needed.

Here are the two estimates used below. We prove them in
Appendices~\ref{zsec} and~\ref{rsec}. All finite decimals in inequalities
are exact rationals.
\begin{lemma}\label{zlemma}
For $t>0$ and $x=e^{-t}$,
\[
 V(x):=1-x^2-0.3x(1+x)(1-x)^2
 \ \le W_1(t)\le\
 U(x):=1-x^2-0.5x^2(1-x)^2 .
\]
\end{lemma}
For $s>0$ write $B(s)=\int_0^\infty e^{-st}V(e^{-t})\dint$ and
$C(s)=\int_0^\infty e^{-st}U(e^{-t})\dint$. Put
\[
 A(s)=s\big(B(s)-B(s+1)/2\big),\qquad
 G(s)=s\big(C(s)-C(s+1)/2\big)+C(s+1)/20-11C(s+2)/40.
\]
\begin{lemma}\label{rlemma}
With $a=0.78$, the following inequalities hold:
\begin{align}
 A(s)+rB(s+1)/2&>1/(s-0.31r+a) &&(s\ge2,\ 1\le r\le s),\label{even}\\
 A(s)+\tfrac23 e^{-s/2}A(3s/2)&>1/(s+a) &&(s\ge2),\label{odd}\\
 s(B(s)-B(s+2)/4)&>1/(s+a) &&(s\ge1),\label{poss}\\
 G(s)&<1/(s+0.90) &&(s\ge1).\label{force}
\end{align}
\end{lemma}

\subsubsection*{Composite visits}
If $n$ is even and composite, $s\ge2$. The sum in
\eqref{entrance} is at least $L$. Hence Lemmas~\ref{zlemma}
and~\ref{rlemma} give
\[
 n\Prb(n\in\ch_0)\ge A(s)+r B(s+1)/2
 >\frac1{s-0.31r+a}\ge\frac1{\log n+a},
\]
using $\log2>0.69$. This includes powers of two.

If $n$ is odd and composite, then $s=\log n\ge\log9>2$.
For $v>0$ the function $v/(e^{(1+t)v}-1)$ is decreasing and convex.
Indeed after rescaling, the sign of its second derivative is that of
$(v-2)e^v+v+2$, nonnegative by two differentiations.
Apply Jensen's inequality to the logarithms of the $k=\Omega(n)\ge2$
prime factors. The excess of the sum in \eqref{entrance} above $s$
is at least
\[
 \frac{s}{e^{(1+t)s/k}-1}\ge s e^{-(1+t)s/2}.
\]
Now \eqref{odd} gives $n\Prb(n\in\ch_0)>1/(s+a)$.

\subsubsection*{Prescribing the first prime}
For an odd prime $p$, let $s=\log p$ and $\alpha_p=\Prb(p\in\ch_0)$.
Let $u_p$ and $v_p$ be the probabilities of first multipliers $(p,2)$
and $(2,p)$, respectively. Put $T=s/(1-p^{-1-t})$.
The entrance formula at $p$ and the two possible entrances at $2p$
give
\begin{align*}
 p\alpha_p&=\int_0^\infty e^{-st}W_1(t)(1-x/2)T\dint,\\
 pu_p&=\int_0^\infty e^{-st}W_1(t)x/2\dint,\qquad
 pv_p=\int_0^\infty e^{-st}W_1(t)(x/2)(1-x/2)T\dint .
\end{align*}
We claim that
\begin{equation}\label{bracket}
 \alpha_p-u_p<w_{\HH}(p)<\alpha_p+v_p.
\end{equation}
For the upper endpoint,
$p(\alpha_p+v_p)\ge s(B(s)-B(s+2)/4)>1/(s+a)$ by \eqref{poss}.
For the lower endpoint, $s\ge\log3>1$ and
\[
 T-s=\frac{s}{p^{1+t}-1}
 \le \frac{\log3}{3^{1+t}-1}\le 0.55 x.
\]
The factor $(1-x/2)(s+0.55x)-x/2$ is nonnegative.
Consequently $p(\alpha_p-u_p)\le G(s)<1/(s+0.90)$ by \eqref{force}.
This proves \eqref{bracket}.

On paths whose second post-initial node is $2p$, choose the order
$(p,2)$ with probability $(w_{\HH}(p)-\alpha_p+u_p)/(u_p+v_p)$,
and $(2,p)$ otherwise. These events for distinct $p$ are disjoint.
Both choices have positive probability. The resulting prime weights
are correct for every odd $p$, hence also for $2$ by \eqref{cross}.
Every other pair has positive probability by the corresponding term
in \eqref{entrance} at its product. Composite visits are unchanged.
This proves Proposition~\ref{chain}.

\section{Stability at the transition}\label{sec:stability}

Write $\pi_h=F_h(\PP)$ and
\[
 K(h)=\inf_{\substack{A\ {\rm primitive}\\ A\ne\PP}}
 \frac{\pi_h-F_h(A)}{F_h(A\triangle\PP)}
 \qquad(0\le h\le\HH).
\]
For a different deformation, $z^{\Omega(n)}/(n(\log n)^z)$,
Vaseghi \cite[Theorem~1.2]{Vas} gives a positive stability constant
for $0<z\le1$. As noted in \cite[Section~3]{Vas}, the case $z=1$
also follows from the estimates in \cite[Section~4]{LP}. We determine
the optimal constant for translations near the crossing.

\begin{theorem}\label{best}
We have $K(h)>0$ for $0\le h<\HH$. There is $h_0<\HH$ such that
\[
 K(h)=\frac{\pi_h-1}{\pi_h+1}\qquad(h_0\le h\le\HH).
\]
On this interval the infimum is not attained. At the crossing
there is an absolute $\eta>0$ such that every primitive set satisfies
\[
 1-F_{\HH}(A)\ge\eta\begin{cases}
 F_{\HH}(\PP\setminus A),&2\in A,\\
 F_{\HH}(\PP\cap A),&2\notin A .
 \end{cases}
\]
\end{theorem}

\begin{proof}
Let $T=\PP\cap A$, $Q=\PP\setminus A$ and $\mathcal B=A\setminus\PP$.
Use the reordered chain of Proposition~\ref{chain}, and let $J$
be the probability of hitting $\mathcal B$. Such a path must start with
two multipliers from $Q$. We prove
\begin{align}
 J&\le(1-\eta)F_{\HH}(Q) &&(2\in T),\label{twoin}\\
 J&\le 1-(1+\eta)F_{\HH}(T) &&(2\in Q).\label{twoout}
\end{align}

First suppose all members of $Q$ exceed a large fixed $y$.
The first two multipliers give
\[
 J\le\sum_{\substack{p,q\in Q\\p\le q}}\Prb(pq\in\ch).
\]
This use of semiprimes is related to the divisor estimate of
\cite[Section~3]{Vas}. Here it suffices to consider the second step,
since the chain is saturated. Uniformly for $q\ge p>y$,
\[
 \Prb(pq\in\ch)\le (1+O(1/\log y))w_0(pq).
\]
Indeed in \eqref{entrance} the sum is at most
$\log(pq)/(1-1/y)$ and $(1-x/2)W_1(t)\le t+O(t^2)$ for all $t>0$
by the Laurent expansion at zero and the bound $W_1(t)\le1$ for larger $t$.
This also treats $p=q$. By partial summation,
\[
 \sum_{q\ge p}\frac{w_0(pq)}{w_0(p)}
 =\sum_{q\ge p}\frac{1}{q(1+\log q/\log p)}
 =\int_1^\infty\frac{du}{u(1+u)}+o(1)=\log 2+o(1)
\]
as $p\to\infty$, using the reciprocal-prime estimate of \cite[Theorem~5]{RS}.
Thus for $y$ sufficiently large
\begin{equation}\label{rough}
 J\le 0.8 F_{\HH}(Q),\qquad F_h(\mathcal B)\le0.9 F_h(Q)
 \quad(0\le h\le\HH).
\end{equation}
For the second inequality use $n>y^2$ on $\mathcal B$ and
$F_{\HH}(\mathcal B)\le J$, increasing $y$ if necessary.

Fix such a $y$. If $2\in T$ and $Q$ contains a prime $q\le y$,
the event of starting with $(q,2)$ has probability bounded below
in terms of $y$. It contributes to $F_{\HH}(Q)$ but cannot lead to
a hit of $\mathcal B$. Since $F_{\HH}(Q)\le1$, this proves \eqref{twoin}.

If $2\in Q$, the paths starting with $(2,p)$, $p\in T$, are
disjoint from hits of $\mathcal B$ and from paths starting in $T$. Each
has probability $\alpha_p+v_p-w_{\HH}(p)$. This is positive by
\eqref{bracket}, and at least a fixed positive multiple of
$w_{\HH}(p)$ uniformly in $p$. Indeed, putting $s=\log p$, we have
$p(\alpha_p+v_p)\ge s(B(s)-B(s+2)/4)\sim 3/(2s)$,
since $B(s)=2/s^2+O(s^{-3})$. This proves \eqref{twoout}.
Together with $F_{\HH}(\mathcal B)\le J$ these estimates prove the
asserted dichotomy.

For $h<\HH$, if $Q$ contains $q\le y$, every hit on $P=q$ occurs
at $n\ge2q$. The proof of Theorem~\ref{thm} gives a deficit of
at least $w_{\HH}(q)(R_h(q)-R_h(2q))$, bounded below in terms
of $h,y$. The denominator defining $K(h)$ is at most $2\pi_h$.
Otherwise \eqref{rough} gives a positive lower bound for the ratio, since $Q$ is nonempty when $A\ne\PP$.
Thus $K(h)>0$.

Finally, for $0.78\le h\le\HH$, \eqref{composite} gives
$F_h(\mathcal B)\le J$, strictly if $\mathcal B\ne\varnothing$. Choose $h_0$ in
this interval, smaller than $\HH$ and sufficiently close to it that
for all $h\in[h_0,\HH]$,
\[
 (1-\eta)\pi_h\le1,\qquad
 \sup_{p\in\PP}w_h(p)/w_{\HH}(p)\le1+\eta .
\]
The supremum is attained at $2$. If $2\in T$, \eqref{twoin} gives
$J\le F_h(Q)/\pi_h$. If $2\in Q$, \eqref{twoout} gives
$J\le 1-F_h(T)/\pi_h=F_h(Q)/\pi_h$. Hence for $A\ne\PP$,
\[
 \frac{F_h(Q)-F_h(\mathcal B)}{F_h(Q)+F_h(\mathcal B)}
 >\frac{\pi_h-1}{\pi_h+1}.
\]
Taking $A=\cL_k$ and letting $k\to\infty$ proves sharpness.
\end{proof}

\begin{corollary}\label{limits}
Fix $h\ge0$. If $F_h(A_j)\to M(h)$ for primitive sets $A_j$, then $A_j$ converges
pointwise to $\PP$ for $h<\HH$ and to $\varnothing$ for $h>\HH$.
At $h=\HH$ every convergent subsequence has limit $\PP$ or
$\varnothing$, and each limit occurs for some extremizing sequence.
\end{corollary}
\begin{proof}
For $h<\HH$ apply Theorem~\ref{best}. For $h>\HH$ membership of
a fixed $n$ costs at least $w_{\HH}(n)-w_h(n)>0$ in the deficit from
$1$. At the crossing each fixed composite is eventually excluded
by \eqref{composite}. Along any convergent subsequence membership
of $2$ is eventually constant, so Theorem~\ref{best} determines the
limit. The primes and the sequence of layers realize both limits.
\end{proof}

\section{Maximizers in bounded ranges of ranks}\label{sec:bound}
Consider $s>1$. For a single pure power the prime comparison can be studied
by comparing ranks \cite{bm}. Martinevski \cite[Theorem 3.1 and Corollaries
3.2, 5.1]{ma} treats pure powers and the comparison of whole layers for
translated sums at $s=1$. In our problem the identity
\begin{equation}\label{lap}
 w_{s,h}(n)=\int_0^\infty e^{-hu}n^{-s-u}\,du
\end{equation}
does not by itself identify the maximizer. Integrating the largest layer
mass at each exponent allows the layer to depend on $u$. We must rule out
every fixed primitive set that draws from several layers.

\begin{theorem}\label{band}
Let $1\le a\le N$ be integers. For $s\ge1$ and $h\ge0$, among primitive
sets restricted to $a\le\Omega(n)\le N$ every maximizer is a whole layer.
The result also holds when we restrict to integers with all prime factors at least a fixed prime, using the corresponding restricted layers.
\end{theorem}

\noindent
For example, among sets of products of two or three primes one need
only compare the full semiprime and three-factor layers.
For $s=1$, taking $a=1$ and letting $N$ increase gives
\[
 \sup_{A\ {\rm primitive}} W_{1,h}(A)
      = \sup_{j\ge1}W_{1,h}(\cL_j).
\]
Theorem~\ref{thm} identifies precisely when this supremum is attained. Theorem~\ref{endpointthm} describes
how the ranks tying the primes grow as $s$ decreases to one.

\subsection{The pure power ratios}\label{ratios}
For the complete prime set, $P_{j+1}(t)/P_j(t)$ decreases strictly in
$j$ and in $t>1$. We recall the argument to make explicit the role of
the pure power cutoff. For $x_p=p^{-t}$ the coefficients $P_j(t)$ are
those of $\prod_p(1-x_p z)^{-1}$. Adjoining a variable $x$ changes
coefficients $B_j$ to $A_j=\sum_{i=0}^j x^iB_{j-i}$. With negative
indices set to zero, we have
\[
 A_j^2-A_{j-1}A_{j+1}
 = A_j B_j-A_{j-1}B_{j+1}
 = \sum_{i=0}^j x^i(B_{j-i}B_j-B_{j-1-i}B_{j+1}).
\]
For log-concave $B$ the terms are nonnegative and the last is $x^jB_j$.
Induct from a single variable and pass to the limit, keeping one
variable aside for strictness when there are at least two variables.
For a fixed $p$ let $A^+$ denote the coefficients after duplicating
$x_p$. The identities $\partial_{x_p}A_j=A^+_{j-1}$ and
$A_j=A^+_j-x_p A^+_{j-1}$ give
\[
 \partial_{x_p}(A_{j+1}/A_j)
 =((A^+_j)^2-A^+_{j+1}A^+_{j-1})/A_j^2\ge0.
\]
By homogeneity the ratio has degree one. Replacing $t$ by $t+u$ for
$u>0$ multiplies each variable by at most $2^{-u}$, so the ratio falls
by at least that factor. The argument first applies to a finite list,
then to its limit. It works for any nonempty set of primes, with
nonstrict log concavity for one prime.

For the full set of primes the ratios tend to infinity as $t\downarrow1$ and to zero as
$t\to\infty$, since $P_1(t)^j/j!\le P_j(t)\le P_1(t)^j$.
Hence $P_2(\tau)=P_1(\tau)$ and $P_3(\sigma)=P_2(\sigma)$ have unique
solutions, with $\sigma<\tau$. Appendix~\ref{cert} verifies
\begin{equation}\label{brackets}
 1.053<\sigma<1.060,\qquad 1.140<\tau<1.141.
\end{equation}
The cutoff $J(s)$ exists since $\sum_{j\ge0}P_j(s)=\zeta(s)$.

\subsection{A bound on the ranks}

The weight on any fixed positive layer is summable even at $s=1$.
Indeed
\[
 W_{s,h}(\cL_j)=\int_0^\infty e^{-hu}P_j(s+u)\,du.
\]
For $j\ge1$, $P_j(1+u)\le(\log\zeta(1+u))^j$ has at most a logarithmic
power singularity at zero and decays exponentially at infinity.
For $s>1$ the unrestricted weight is summable as well.
In either setting the primitive subsets form a closed subspace of
the compact product of binary choices, and the weight is continuous by
uniform tail bounds. Thus maximizers exist.

\begin{lemma}\label{compress}
For $s>1$ every unrestricted maximizer has rank at most $J(s)$
at every member. Among primitive sets consisting only of composites
the analogous bound is $\max(2,J(s))$. In both cases every maximizer
is a whole layer.
\end{lemma}
\begin{proof}
Write $w=\wt$.
We first bound the ranks without trying to obtain the best cutoff.
Take $a=1$ in the unrestricted problem and $a=2$ in the
composite problem. Let $I$ consist of the proper divisors of members
of a maximizer $A$, together with all positive integers of rank below $a$. Its minimal excluded elements form a primitive set
of ranks at least $a$ containing $A$, hence equal $A$ by positivity. The weight of this
boundary is the weight of all $n\ge2$ with $n/p\in I$ for each prime
$p\mid n$, less the weight of $I\setminus\{1\}$.

Choose an integer $M>4\zeta(s)$ and remove from $I$ the set $D$ of
members of rank at least $M$. This leaves a divisibility ideal.
Each $n$ lost from the first sum has rank greater than $M$, so
\emph{all} its immediate divisors belong to $D$. Assign the fraction
$\nu_p(n)/\Omega(n)$ of its weight to $n/p$, where $\nu_p$ denotes
the exponent of $p$. The total received by $x\in D$ is at most
\[
 \frac{w(x)}{\Omega(x)+1}\sum_p(1+\nu_p(x))p^{-s}
 \le w(x)\frac{\zeta(s)+\Omega(x)/2}{\Omega(x)+1}
 < \tfrac34 w(x).
\]
The second sum decreases by the full weight of $D$. Optimality thus
forces $D$ to be empty, so every member of $A$ has rank at most $M$.

Apply Theorem~\ref{band}, proved below independently, to ranks $a$ through
$M$. Thus $A$ is a layer. By log concavity and the strict decrease of
$P_{j+1}(t)/P_j(t)$ in $t$ (proved in Section~\ref{ratios}),
$P_{j+1}(t)<P_j(t)$ whenever $j\ge J(s)$ and $t>s$.
Integration gives strict descent of the shifted layer weights beyond
$J(s)$. This proves both cutoffs and Theorem~\ref{main}.
\end{proof}
It remains to prove Theorem~\ref{band}.

\section{The structure of a maximizer}
\label{structure}
Here and in Section~\ref{compare} write $w(n)=\wt(n)$. In this section use only primes at least a fixed prime $p_0$
and integers supported on them. The case $p_0=2$ includes all integers.
Fix $1\le a\le N$ and a maximizing primitive set $A$ in that range
of ranks. We identify primitive sets with antichains under divisibility.
A divisibility ideal contains every divisor of each of its members.

\paragraph{Compression.}
All weights are positive, so $A$ is inclusion-maximal within the
allowed ranks. Let $I$ consist of all proper divisors of members of
$A$, together with every number of rank below $a$. Then $I$ is a
divisibility ideal and lies in ranks $0,\ldots,N-1$. Its minimal
excluded elements are precisely $A$. Indeed they have ranks in $[a,N]$
and each must be comparable with some member of $A$. Neither strict
comparison is possible. Conversely every element of $A$ is minimally excluded.

Call an ideal admissible if it contains all ranks below $a$ and none
at or above $N$. For any such ideal its minimal excluded elements
form an eligible antichain with weight
\[
 V(I)=\sum_{n\ge2}w(n)\big(
 \mathbf 1_{n/p\in I\ \text{for every prime }p\mid n}
 -\mathbf 1_{n\in I}\big).
\]
We call the first indicator the \emph{parent condition}.
It fails automatically above rank $N$, so all sums converge absolutely.

Suppose $p<q$ are primes and
$T=\{u:pu\in I,\ qu\notin I\}$ is nonempty.
For every $x\ge1$, deleting $p(T\cap[x,\infty))$ leaves a divisibility ideal.
In fact any multiple $puv\in I$ of a deleted integer also has $quv\notin I$.
Let $C$ consist of the $v$ for which $pv$ satisfies the parent condition
and $v/\ell\in T$ for some prime $\ell\mid v$.
Every parent condition lost in the deletion corresponds to some $v\in C$
with $v\ge2x$. Both $pu$ and $qu$ have ranks in $[a,N-1]$ for $u\in T$,
so deleting $pu$ or adding $qu$ respects the rank constraints.
Optimality gives
\[
 \sum_{v\in C,\ v\ge 2x} w(pv)
 \ge \sum_{u\in T,\ u\ge x} w(pu).
\]
The ratio $R(t)=w(qt)/w(pt)=(p/q)^s(h+\log(pt))/(h+\log(qt))$ is bounded and strictly increasing.
For a real threshold $z\ge2$ take $x=z/2$. The measure on $v$
thus dominates in every upper tail the measure on $2u$, including
total mass. Summing against this increasing positive ratio gives
\[
 \sum_{v\in C}w(qv)\ge
 \sum_{u\in T}w(pu)R(2u)>\sum_{u\in T}w(qu).
\]
But $I\cup qT$ is an ideal. For $u\in T$, the parent $u$ of $qu$
belongs to $I$, and each $q(u/\ell)$ with $\ell\mid u$ prime belongs
to $I$ or $qT$ since $p(u/\ell)\in I$. For $v\in C$, the parent condition at $qv$
is newly satisfied. Indeed, $v\in I$, and for each prime $\ell\mid v$
the relation $p(v/\ell)\in I$ implies $q(v/\ell)\in I\cup qT$.
At least one such parent was missing. This contradicts optimality.
Thus replacing a prime factor by any larger prime preserves membership in $I$.

\paragraph{The last change of prime.}
The ranks in $I$ are bounded by $N-1$. At each rank
the nondecreasing tuples of prime indices arising in $I$ form an upper set
in the componentwise order on nondecreasing tuples.
There are only finitely many minimal tuples by Dickson's lemma.
Indeed an infinite sequence has a nondecreasing subsequence in each
successive coordinate, which precludes an infinite antichain.
Take a bound for the indices in all these minimal tuples over all
ranks (use zero if there are no indices). Replacing a prime above this
bound by another above it cannot change which minimal tuples are
dominated after sorting. Membership therefore remains unchanged.
Let $m$ be the least prime $\ge p_0$ for which all slices
$\{u:pu\in I\}$ with prime $p\ge m$ coincide.
If $m=p_0$ then $I$ is a union of whole ranks and $A$ is a single rank.
Otherwise let $r$ be the preceding prime and $Q=\{p:p\ge m\}$.

Write $L_i$ for rank $i$ on $Q$, with $L_0=\{1\}$.
For $d$ supported on primes less than $m$, let $k(d)$ be the least $i$
such that $dL_i$ lies outside $I$. Thus $dL_i\subset I$ precisely for
$i<k(d)$. For $p\le r$ prime, $k(dp)\le k(dr)\le\max(0,k(d)-1)$,
by replacement. Since the slices at $m,r$ differ, some $u$ satisfies
$mu\in I$ and $ru\notin I$. Factoring $u$ into its part $d$ below $m$
and a member of $L_i$ gives $i+1<k(d)$ and $k(dr)\le i$.
Take a divisibility-minimal
$d$ for which $\ell=k(dr)<k(d)-1$, and set $k=k(d)$.
Every prime $p\mid d$ satisfies
$k(d/p)\ge k+1$ and $k(rd/p)=k(d/p)-1\ge k$.

For any $\ell+1\le t<k$, deleting the sets $dL_t,\ldots,dL_{k-1}$
leaves a divisibility ideal. No multiple of a removed element by a prime below $m$ lies in $I$
as $k(dp)\le\ell$ for every $p\le r$. The lost parent conditions are
exactly at $dL_{t+1},\ldots,dL_k$. Indeed a low-prime extension
$dpL_j$, $j\ge t$, was already blocked by $dpL_{j-1}$, and all parents
of $dL_{j+1}$ were present since $k(d/p)\ge k+1$.
Next consider, from the original ideal, adding
$rdL_\ell,\ldots,rdL_{t-1}$. This preserves the ideal and gains
the parent conditions at $rdL_{\ell+1},\ldots,rdL_t$.
All parents formed by removing low primes are present by
$k(d)=k$ and $k(rd/p)\ge k$ for $p\mid d$.
Both changes respect the rank restrictions. Indeed $rdL_\ell$ lies
outside $I$, so $\Omega(d)+\ell+1\ge a$. Also $dL_{k-1}\subset I$,
so $\Omega(d)+k-1\le N-1$. Writing $W$ for total weight and cancelling
the intermediate terms in $V$ gives
\[
 W(dL_k)\ge W(dL_t), \qquad
 W(rdL_t)\le W(rdL_\ell)\qquad(\ell<t<k).
\]
Put $y=h+\log d$ and $U_j(s,v)=W_{s,v}(L_j)$, so $U_0(s,v)=1/v$
for $v>0$. Use $t=\ell+1$ for the deletion and $t=k-1$ for the addition.
Cancelling $d^{-s}$ and $(rd)^{-s}$, respectively, gives
\begin{equation}\label{forbidden}
 U_k(s,y)\ge U_{\ell+1}(s,y),\qquad
 U_{k-1}(s,y+\log r)\le U_\ell(s,y+\log r).
\end{equation}
The rest of the proof shows that these inequalities are incompatible.

\section{Comparing layers with no small prime factors}\label{compare}

\subsection{Transport from exponent one}

Let $m\ge3$ be prime, $r$ the preceding prime, $b=\log r$, and
$Q=\{p\text{ prime}:p\ge m\}$. For $j\ge0$ put
\[
 a_j(t)=\sum_{\substack{\Omega(n)=j\\ p\mid n\,\Rightarrow\,p\in Q}}n^{-t},
 \qquad
 U_j(s,h)=\int_0^\infty e^{-hu}a_j(s+u)\,du .
\]
Here $p$ denotes a prime, $a_0=1$ and $a_j=0$ for $j<0$.
We use $t>1$, $s\ge1$ and $h\ge0$, with $h>0$ when $j=0$.
The integral equals the sum of $n^{-s}/(\log n+h)$ on the same layer.

\begin{lemma}\label{lem:rough-transport}
Let $\ell\ge0$ and $k\ge\ell+2$ be integers.
Set $g=k-\ell-1$, $d_j=a_j-a_{j-g}$ and $D_j=U_j-U_{j-g}$ for $j\ge g$.
Suppose that for some $h_0>0$,
\[
 D_k(1,h_0)<0,\qquad D_{k-1}(1,h_0+b)>0 .
\]
Then for every $s\ge1$ and $h\ge0$,
\[
 U_k(s,h)\ge U_{\ell+1}(s,h)
 \quad\Longrightarrow\quad U_{k-1}(s,h+b)>U_\ell(s,h+b).
\]
\end{lemma}

\begin{proof}
\emph{A determinant for differences.}
For a summable list $x$ of at least two positive numbers with $\max x_i<1$,
write
\[
 A_j=[z^j]\prod_i(1-x_i z)^{-1},\qquad C_j=A_j-A_{j-g},
\]
with negative indices zero. The log-concavity argument in Section~\ref{ratios}
gives $A_j^2>A_{j-1}A_{j+1}$ for $j\ge1$. Thus $A_j/A_{j-g}$ decreases strictly
for $j\ge g$. This ratio is eventually below one since $A_j\to0$ by
convergence at $z=1$. Hence $C_j$ starts positive, has at most one zero
and ends negative.

We claim $C_j^2\ge C_{j-1}C_{j+1}$ for $j\ge1$.
For any $v>0$ the sequence $E_i=C_i-vC_{i-1}$ has at most two changes
of sign, ignoring zeros. The coefficients of $(1-z^g)(1-vz)$ have this
property. Multiplication by $(1-xz)^{-1}$ preserves the bound, since
the new coefficients are positive multiples of the partial sums of
the old ones weighted by $x^{-i}$. Partial sums cannot have more sign
changes than their summands. Pass to infinite lists by coefficientwise
convergence, since any violation has a finite witness of strict signs.
Failure of the claim would require three consecutive $C_i$ of the same
strict sign with $C_j/C_{j-1}<v<C_{j+1}/C_j$ for some $v>0$.
For positive terms $E_j<0<E_{j+1}$, followed by a negative $E_i$
at the first nonpositive $C_i$. For negative terms $E_j>0>E_{j+1}$,
preceded by a negative $E_i$ at the first negative $C_i$.
Both contradict the bound since $E_0=1$.

\emph{The ratio in the exponent.}
Let $R=C_k/C_{k-1}$ wherever the denominator is nonzero.
A superscript $+$ duplicates one variable $x_i$.
Differentiating the generating function gives
$\partial_{x_i} C_j=C^+_{j-1}$, and $C_j=C^+_j-x_i C^+_{j-1}$. Thus
\[
 \partial_{x_i}R=\frac{(C^+_{k-1})^2-C^+_k C^+_{k-2}}{C_{k-1}^2}\ge0,
 \qquad
 \sum_i x_i\partial_{x_i}R
 = R+g\frac{A_{k-g}A_{k-1}-A_{k-1-g}A_k}{C_{k-1}^2}\ge R .
\]
The second identity follows by homogeneity of each $A_j$.
For $x_p=p^{-t}$ write $R(t)=d_k(t)/d_{k-1}(t)$.
These differentiations commute with summation locally for $t>1$
since $\sum_p (1+\log p)p^{-t}$ converges locally uniformly and
the fixed-degree coefficients with a duplicate are uniformly bounded
there. Consequently when $R(t)>0$,
\[
 R'(t)=-\sum_{p\in Q} (\log p)x_p\partial_{x_p}R
 \le -(\log m)R(t).
\]
In particular $e^{bt}R(t)$ decreases strictly on each common-sign
interval of the two differences.

For $j\ge g$ each $d_j(t)$ goes from positive to negative with a unique
zero $t_j$. Indeed $a_j/a_{j-g}$ decreases strictly in $t$ by the same
derivative argument applied to consecutive ratios of the $A_i$ and
then taking products. Its endpoint limits are infinity and zero by
$S^i/i!\le a_i\le S^i$, where $S=\sum_{p\in Q} p^{-t}$.
Strict log concavity gives $t_k<t_{k-1}$.

\emph{Transport of the zeros.}
For fixed $j$, $a_j(1+u)\le(\log\zeta(1+u))^j$ for $u>0$, which
gives an integrable bound near zero. At infinity $a_j(1+u)=O_j(2^{-ju})$
for $j\ge1$. These bounds justify continuity up to $s=1$ by domination,
including for $D_{k-1}$ when $\ell=0$ since its shift is at least $b>0$.
For $1\le s<t_j$, the sign of $D_j(s,h)$ can change only from
negative to positive as $h$ increases, and the change is strict.
Indeed $e^{h(t_j-s)}D_j(s,h)$ has strictly positive derivative by the sign of
$(t_j-s-u)d_j(s+u)$. It is eventually positive by integration over
any closed nondegenerate subinterval of $(0,t_j-s)$.
For $s\ge t_j$ the integral is negative.

We have $D_k(s,h_0)<0$ for all $s\ge1$. Up to $t_k$ use
\[
 e^{-sh_0}D_k(s,h_0)=\int_s^\infty e^{-h_0 v}d_k(v)\,dv ,
\]
which decreases there. For $1\le s<t_k$ write $H(s)>h_0$ for the
unique zero of $D_k(s,\cdot)$. It is continuous, and differentiable
for $s>1$ since $\partial_h D_k>0$ there. We show that
$G(s)=D_{k-1}(s,H(s)+b)$ stays positive. It starts positive by hypothesis.

At a putative zero $1<s<t_k$, put $h=H(s)$, $c=R(s)>0$, and
\[
 B(u)=e^{bu}d_k(s+u)-c\,d_{k-1}(s+u).
\]
This function is negative for $0<u<t_k-s$ by the ratio inequality,
and stays negative through $t_{k-1}-s$ by the opposed signs.
Beyond that point both differences are negative and the same ratio
inequality permits only a change from negative to positive.
Since $\int_0^\infty e^{-(h+b)u}B(u)\,du=0$, the change occurs, and
multiplying by $u$ makes the integral strictly positive. Hence
\[
 0<\partial_h D_k(s,h)< c\,\partial_h D_{k-1}(s,h+b).
\]
At a zero of $D_j$ its $s$-derivative is $-d_j(s)$ by the shifted
integral formula. Thus
\[
 G'(s)=-d_{k-1}(s)
       +d_k(s)\frac{\partial_h D_{k-1}(s,h+b)}{\partial_h D_k(s,h)}>0 .
\]
This is impossible at the first zero of a function starting positive.
Since $D_k(s,h)\ge0$ requires $s<t_k$ and $h\ge H(s)$, the strict
sign rule for $D_{k-1}$ finishes the proof.
\end{proof}

\subsection{A uniform interval for prime cutoffs at least eleven}
\label{sec:large-rough}

\begin{lemma}\label{lem:large-rough}
Let $m\ge11$ be prime, let $r$ be the preceding prime, and put
\[
 M=\log m,\qquad b=1.465,\qquad
 \delta=\begin{cases}0.138 & (m=11),\\0.150 & (m\ge13).\end{cases}
\]
Write $U_j(1,h)$ for the sum of $1/(n(h+\log n))$ over integers with
$\Omega(n)=j$ and all prime factors at least $m$, including $U_0(1,h)=1/h$.
For every $j\ge0$,
\[
 U_{j+1}(1,bM)<U_j(1,bM),\qquad
 U_{j+1}(1,2(1+\delta)M)>U_j(1,2(1+\delta)M).
\]
The two shifts differ by less than $\log r$.
\end{lemma}

\begin{proof}
We first bound the error in approximating a weighted prime sum by an integral.
Put $S(v)=\sum_{m\le p\le e^v}(\log p)/p$. We claim that
\begin{equation}\label{eq:large-discr}
 (v-(1+\delta)M)_+\le S(v)\le v-M+0.104M\qquad(v\ge M),
\end{equation}
where $x_+=\max(x,0)$. By Rosser and Schoenfeld \cite[Theorem 5]{RS},
$\sum_{p\le e^v}1/p=\log v+B+E(v)$ with $|E(v)|\le1/(2v^2)$
for $v\ge\log286$. Hence for $v\ge T\ge\log317$,
\begin{equation}\label{eq:large-rs}
 \left|\sum_{e^T<p\le e^v}\frac{\log p}{p}-(v-T)\right|
 \le \frac1{2v}+\frac1{2T}+\int_T^v\frac{du}{2u^2}=\frac1T.
\end{equation}
For $m>317$, let $T$ tend to $M$ from below and use $1/M^2<0.104$.
For $11\le m\le317$, take $T=\log317$. For every prime $m\le p\le317$
we check the first line below, and for each $m$ we check the second.
\[
 \begin{split}
 S((\log p)^-)&\ge\log p-(1+\delta)M,\qquad
 S(\log p)\le\log p-M+0.104M,\\
 T-(1+\delta)M+1/T&\le S(T)\le T-M+0.104M-1/T .
 \end{split}
\]
These suffice since $S(v)-v$ decreases between consecutive jumps.
The last line and \eqref{eq:large-rs} cover $v>T$.

For $d\ge1$ and $t>0$ set
$B_d(t)=\sum_{p\ge m}(\log p)p^{-d(1+t)}$.
Since $B_1(t)=t\int_M^\infty S(v)e^{-tv}\,dv$,
\eqref{eq:large-discr} gives
\begin{equation}\label{eq:large-lap}
 e^{-(1+\delta)Mt}\le tB_1(t)
 \le e^{-Mt}(1+0.104Mt).
\end{equation}
For $d\ge2$ define $B_d(0)$ by the same convergent sum. With $K=2.32$,
\begin{equation}\label{eq:large-repeats}
 \sum_{d\ge2}K^{d-1}B_d(0)
 =\sum_{p\ge m}\frac{K\log p}{p(p-K)}
 \le\sum_{11\le p\le317}\frac{K\log p}{p(p-K)}
       +\frac{K(1+1/T)}{317-K}
 <0.105\log11 ,
\end{equation}
where $T=\log317$. Indeed, by \eqref{eq:large-rs} the tail of
$\sum (\log p)/p^2$ beyond $317$ is at most
$\int_T^\infty (v-T+1/T)e^{-v}\,dv=(1+1/T)/317$.

Write $A_j(t)=a_j(1+t)$ for the sum of $n^{-1-t}$ over the same integers as $U_j$.
In particular $A_0(t)=1$. The integral
$U_j(1,h)=\int_0^\infty e^{-ht}A_j(t)\,dt$ converges for $h>0$, since
$A_j(t)\le A_1(t)^j\le(\log\zeta(1+t))^j\le(\log(1+1/t))^j$.
Counting the divisors $p^d$ of each integer gives
\[
 -A'_{j+1}(t)=\sum_{d=1}^{j+1}B_d(t)A_{j+1-d}(t).
\]
All the integrations below can be performed term by term by positivity.
We have
\begin{equation}\label{eq:large-avg}
 U_{j+1}(1,h)=\int_0^1\!\int_0^\infty e^{-uht}(-t A'_{j+1}(t))\,dt\,du .
\end{equation}
Indeed $\int_0^1(\log n)/(\log n+uh)^2\,du=1/(\log n+h)$ for $n>1$.
For the lower bound keep only $d=1$ and use \eqref{eq:large-lap} to obtain
\[
 U_{j+1}(1,h)\ge\int_0^1 U_j(1,(1+\delta)M+uh)\,du.
\]
At $h=2(1+\delta)M$ this exceeds $U_j(1,h)$ by strict convexity.

To bound the other terms, put $I_j(L)=\int_0^\infty t e^{-Lt}A_j(t)\,dt$.
For $j\ge1$ and $L\ge M$,
\[
 2 I_j(L)\ge\int_0^\infty t e^{-Lt}(-t A'_j(t))\,dt
 \ge I_{j-1}(L+(1+\delta)M)
 \ge (1+\delta/2)^{-2} I_{j-1}(L+M).
\]
The first inequality uses $\log n/(L+\log n)\le1$ term by term.
The second follows from \eqref{eq:large-lap}, and the third uses $L+M\ge2M$.
Since $2(1+\delta/2)^2<K$, iteration gives
\[
 I_{j+1-d}(L+(d-1)M)\le K^{d-1}I_j(L)
 \qquad(1\le d\le j+1).
\]
Use $B_d(t)\le e^{-dMt}B_d(0)$ for $d\ge2$, and apply this estimate
at $L=M+uh$ in \eqref{eq:large-avg}. Together with
\eqref{eq:large-lap} and \eqref{eq:large-repeats} it gives
\[
 U_{j+1}(1,h)\le\int_0^1
 \big(U_j(1,M+uh)+c_j M I_j(M+uh)\big)\,du ,
 \qquad c_0=0.104,\quad c_j=0.209\quad(j\ge1).
\]

Take $h=bM$. For each term let $x=(\log n)/M$, $A=x+1+b/2$ and
$D=(x+1)(x+1+b)$. Then
\[
 \int_0^1\frac{du}{x+1+bu}\le\frac1A+\frac{b^2}{12AD},
 \qquad \int_0^1\frac{du}{(x+1+bu)^2}=\frac1D.
\]
For the first bound expand about the midpoint. The series is
$A^{-1}\sum_{k\ge0}(b/(2A))^{2k}/(2k+1)$, and $1/(2k+1)\le1/3$
for $k\ge1$. It remains to check
\[
 (1-b/2)D-(b^2/12+c_j A)(x+b)>0.
\]
For $j=0$ substitute $x=0$. For $j\ge1$ we have $x\ge1$ and the
quadratic has positive coefficients in $x-1$.
This proves the first inequality in the lemma.

Finally, $(2(1+\delta)-b)\log m<\log r$ follows from $r>m/2$
for $m>317$ and direct evaluation for $11\le m\le317$.
The script \texttt{lean/layers/large.py} checks all finite inequalities above
with rational arithmetic. To bound $\log z$ it reduces $z$ by powers of
two to $1\le y\le2$ and sets $a=(y-1)/(y+1)$. The expansion
$2\sum_{k=0}^{11}a^{2k+1}/(2k+1)$ gives a lower bound for $\log y$,
with error at most $2a^{25}/(25(1-a^2))$.
\end{proof}

\subsection{The cutoffs 3, 5 and 7}\label{sec:small}
Here $s=1$. Abbreviate $U_j=U_j(1,h)$ when the shift is clear.
The argument uses a uniform coefficient bound, followed by a finite check.
All terminating decimals used in inequalities are exact.

\begin{lemma}\label{small}
For $m=3,5,7$ and all $\ell\ge0$, there exist $0<L<H<L+\log r$ such that
\[
 U_{\ell+1}(1,L)> U_k(1,L),\qquad
 U_\ell(1,H)<U_{k-1}(1,H)\qquad(k\ge \ell+2).
\]
\end{lemma}
\begin{proof}
The following table specifies the shifts.
\[
\begin{array}{cccc}
\toprule
 m&\ell& L &H\\ \midrule
 3&0,1,2,3& 1.65,\ 1.65,\ 1.53,\ 1.41 & L+0.69\\
 3&4,5,6,7& 1.29,\ 1.17,\ 1.07,\ 0.97 & L+0.69\\
 3&\ge8&0.73&1.42\\
 5&\ge0&2.55&3.60\\
 7&\ge0&3.10&4.65\\
\bottomrule
\end{array}
\]
In the first two rows take entries in matching order.
One reason to separate the first eight comparisons is that the crossing
of adjacent odd layers drifts substantially with rank.

\paragraph{Controlling all high ranks.}
Put $\rho=2.8$ and, for $t>0$, write
\[
 F(z,t)=\prod_{p\ge m}(1-zp^{-1-t})^{-1},
 \qquad G(z,t)=e^{-ht}t^z F(z,t).
\]
Use $0.73\le h\le4.65$. We claim that
\begin{equation}\label{tail}
 U_j = G(1,0)+2^{-j-1}G(2,0)(X_m-h)+E_j,\qquad
 |E_j|\le 10^{13}\rho^{-j},
\end{equation}
where
\[
 X_m=2\left(\gamma+\sum_{p<m}\frac{\log p}{p-1}
          -\sum_{p\ge m}\frac{\log p}{(p-1)(p-2)}\right).
\]
Here $G(z,0)$ denotes the continuous extension.
For $0\le t\le1$ write $Z=t\zeta(1+t)$, $Z(0)=1$. Then
\begin{align*}
 \log G(z,t)={}&-ht+z\left(\log Z-\sum_{p<m}p^{-1-t}\right)\\
 &+\sum_{a\ge2}\frac{1}{a}
 \left(z^a\sum_{p\ge m}p^{-a(1+t)}-z\sum_p p^{-a(1+t)}\right).
\end{align*}
Differentiating at $(2,0)$ gives $G_t(2,0)=G(2,0)(X_m-h)$,
using $Z'(0)=\gamma$. Also
\[
 G(1,0)=\prod_{p<m}(1-1/p),\quad
 G(2,0)=G(1,0)^2\prod_{p\ge m}\left(1+\frac1{p(p-2)}\right)
 >1/20.
\]

Here are bounds justifying the expansion with ample room in the constants.
On $|z|\le\rho$, $0\le t\le1$, we have
\[
 |G|\le 10^6,\qquad |(\log G)_t|\le400,\qquad
 |(\log G)_{tt}|\le 20000 .
\]
Indeed $1\le Z\le 2$ by the integral test. The formula
$Z=1+t-t(1+t)\int_1^\infty \{x\}x^{-2-t}\,dx$
bounds $|Z'|\le6$ and $|Z''|\le12$ using
$\int_1^\infty(\log x)^i x^{-2}\,dx=i!$ for $i=0,1,2$.
For the undifferentiated series use
\[
 \sum_{n\ge2}\sum_{a\ge2}\frac{1}{a n^a}\le\tfrac12,\qquad
 \sum_{n\ge3}\sum_{a\ge2}\frac{(\rho/n)^a}{a}
 \le\log 15-\rho/3+\frac{\rho^2}{6(1-\rho/4)}<6.2.
\]
With $\sum_{p<m}1/p<1.04$ these give the bound on $|G|$.
For the first and second derivatives of the double sums, respectively, use
$\sum_{a\ge2}v^a=v^2/(1-v)$ and
$\sum_{a\ge2}a v^a\le 2v^2/(1-v)^2$, with
$v=\rho/n$ or $1/n$. Use $1/(1-v)\le15$ or $2$ respectively,
$\log n\le\sqrt n$, $\log^2 n\le 3\sqrt n$, and
$\sum_{n\ge3} n^{-3/2}\le\sqrt2$, $\sum_{n\ge2} n^{-3/2}\le2$.
These bounds also justify both differentiations uniformly.

For $|z|<1$ integrate $e^{-ht}F(z,t)$ over $0<t<\infty$ to get
$\sum_{j\ge0}U_j z^j$. Over $(0,1)$ subtract the first two Taylor terms of
$G(z,t)$ before integrating against $t^{-z}$. This continues the sum to
$|z|\le\rho$ apart from
\[
 \frac{G(z,0)}{1-z}+\frac{G_t(z,0)}{2-z}.
\]
The analytic remainder of the small-$t$ integral is bounded by
$10^{11}/(3-\rho)$ since $|G_{tt}|\le 2\cdot10^{11}$.
For $t\ge1$, $|F(z,t)|\le
\exp(\rho\sum_{n\ge3}n^{-2}/(1-\rho/9))<10$.
After replacing the two numerators by their values at the respective
poles and subtracting those fractions, the resulting analytic function
has modulus below $10^{13}$ on $|z|=\rho$.
Cauchy's coefficient bound proves \eqref{tail}.

The script \texttt{lean/layers/certify.py} bounds the three $X_m$ in
$(0.81,0.84)$, $(3.00,3.04)$ and $(4.07,4.11)$, respectively.
It sums through 10000 and bounds the remaining positive sum by
$2(1+\log 10000)/10000$, using the integral test.
Thus at the last three pairs of shifts $X_m-L>0.07$ and $H-X_m>0.07$.
For $j\ge129$ we have
\[
 10^{13}(1+\rho)\rho^{-j}<\frac{0.07}{20}\,2^{-j-1}.
\]
Consequently $U_j(1,L)<U_{j-1}(1,L)$ and $U_j(1,H)>U_{j-1}(1,H)$
throughout this tail. For the first two rows \eqref{tail} gives
$|U_j-1/2|<10^{-30}$ for $j\ge129$, using $G(2,0)<3$ by its product.

\paragraph{Finite comparisons.}
For the last three rows the script checks the same two adjacent signs
for $9\le j\le128$ if $m=3$, and for $1\le j\le128$ otherwise.
For each $\ell$ in the first two rows it checks
\begin{align*}
 U_{\ell+1}(1,L)&>\max\left(\{1/2+10^{-30}\}\cup
      \{U_j(1,L):\ell+2\le j\le128\}\right),\\
 U_\ell(1,H)&<\min\left(\{1/2-10^{-30}\}\cup
      \{U_j(1,H):\ell+1\le j\le128\}\right).
\end{align*}
Together these comparisons and the tail bounds imply the lemma.

Here are details of the numerical enclosure. Substitute $t=e^x$ in
$U_j=\int_0^\infty e^{-ht}a_j(1+t)\,dt$. Apply the trapezoidal sum with
step $1/14$ in $x$, retaining $-420\le x\le6$.
The infinite grid has relative error at most
\[
 12/(\exp(2\pi\cdot1.4\cdot14)-1)<10^{-52}.
\]
Indeed each summand of the integrand is $n^{-1}e^x\exp(-c e^x)$,
$c=h+\log n$. Its Fourier transform at frequency $\xi$ in angular units
has modulus at most $e^{-1.4|\xi|}/(nc\cos(1.4))$ by shifting the contour
by $\pm1.4i$. The vertical ends vanish by exponential decay on the left
and faster decay on the right. Apply Poisson summation to this smooth,
rapidly decreasing function, sum the nonzero frequencies and use
$\cos(1.4)>1/6$. Positivity allows addition of the bounds over $n$.

For the left tail use
$a_j(1+t)\le2^j F(1/2,t)\le2^j\sqrt{\zeta(1+t)}$
by the Euler product. The omitted sum is at most
$2^{130}e^{-210}<10^{-52}$ by integrating the increasing majorant
$2^{129}e^{x/2}$ up to $-420$. For $x>6$, $a_j(1+t)\le\zeta(1+t)<2$.
The decreasing majorant $2e^x\exp(-0.73e^x)$ gives a right tail
below $3\exp(-0.73e^6)<10^{-52}$.

At each node put $v=1+t$. First form the series for all primes,
truncated after degree 128,
\[
 \exp\left(\sum_{j=1}^{128}\frac{z^j}{j}
 \sum_{i\ge1}\frac{\mu(i)}i\log\zeta(ijv)\right).
\]
This is the Euler product by M\"obius inversion. Multiply it by
$1-zp^{-v}$ for each excluded prime. For each $j$ the omitted terms
with $ij>224$ in the inner sum total at most $3\cdot 2^{-224}$ in
absolute value, since $\log\zeta(y)\le3\cdot2^{-y}$ for $y\ge2$.
When $x<-120$ the integral test gives
$0\le\log\zeta(1+t)+x\le t$.
For integers $d\ge2$, the change from $\log\zeta(d)$ to
$\log\zeta(d(1+t))$ is at most $3d e^{-120}$, since
$\sum_{n\ge2}(\log n)n^{-2}<3$. The script encloses all operations
with Arb ball arithmetic at 384-bit precision. If $Y$ encloses the
finite grid result, widening by $10^{-51}(1+|Y|)$ covers both tails
and the relative error. Every comparison uses strict separation.
\end{proof}

\subsection{Completion of the layer classification}
\begin{proof}[Proof of Theorem~\ref{band}]
If the maximizer is not a layer, Section~\ref{structure} gives $m>p_0$,
$\ell\ge0$, $k\ge\ell+2$ and $y=h+\log d\ge0$ with
\[
 U_k(s,y)\ge U_{\ell+1}(s,y),\qquad
 U_{k-1}(s,y+\log r)\le U_\ell(s,y+\log r).
\]
For $m\ge11$ use the two shifts $L,H$ of Lemma~\ref{lem:large-rough}.
Summing the adjacent differences gives the comparisons of
Lemma~\ref{small}, which covers the other cases. In all cases
$U_k(1,L)<U_{\ell+1}(1,L)$ and $U_{k-1}(1,H)>U_\ell(1,H)$.
Since $H<L+\log r$, the strict sign rule in the proof of
Lemma~\ref{lem:rough-transport} preserves the second sign at $L+\log r$.
That lemma with $h_0=L$ contradicts the two displayed inequalities.
This proves Theorem~\ref{band} and hence Theorem~\ref{main}.
\end{proof}

\section{The transition from the primes to composite layers}\label{transition}
Theorem~\ref{main} reduces the remaining part of Theorem~\ref{family}
to a finite list of comparisons. We first identify which layers can
meet the primes as $h$ increases.

\begin{corollary}\label{crossing}
Fix $s>1$. For each $2\le j\le J(s)$ with $P_j(s)>P_1(s)$,
there is a unique $h_j(s)>0$ at which
\[
 W_{s,h_j(s)}(\cL_j)=W_{s,h_j(s)}(\cL_1).
\]
The primes maximize the shifted sum exactly for
$0\le h\le\min_j h_j(s)$, with the minimum of the empty family
interpreted as infinity. At a finite threshold the full list of
maximizers is the primes and the layers realizing this minimum.
\end{corollary}

\begin{proof}
At $h=h_*$ the primes are the unique maximizer at $s=1$ by
Theorem~\ref{thm}. The support equivalence and Lemma~\ref{transfer}
with multiplier $n^{1-s}$ give strict prime optimality at $s>1$
and this shift, hence also at all smaller shifts.

Fix $j\ge2$. If $P_j(s)\le P_1(s)$, Section~\ref{ratios} implies
$P_j(s+u)<P_1(s+u)$ for every $u>0$, so integration in \eqref{lap}
gives strict inequality at every finite shift. Otherwise
$hW_{s,h}(\cL_i)\to P_i(s)$ for $i=1,j$ by dominated convergence.
Thus a crossing exists by continuity. To prove uniqueness, let $u_0>0$
be the unique point where $P_j(s+u_0)=P_1(s+u_0)$.
The difference of these masses is positive before $u_0$ and negative
afterwards. Increasing $h$ by $\delta>0$ multiplies the integrand of
the difference by $e^{-\delta u}$. Comparing this multiplier to its
value at $u_0$ shows that any nonnegative difference of the integrated
sums becomes strictly positive. Theorem~\ref{main} now gives both the
criterion and all its equality cases.
\end{proof}

For $s\ge\tau$ the cutoff is $J(s)=1$. Thus only the primes win, and
letting $h\to\infty$ after multiplying the comparison by $h$ gives the
pure power inequality as well. For $1<s<\tau$ the semiprimes are eligible,
so the minimum in Corollary~\ref{crossing} is finite. Denote it by $H(s)$.
Write $\CS$ for the maximum over primitive sets of composites. By
Lemma~\ref{compress},
\[
 \CS=\max_{2\le j\le\max(2,J(s))}\ww(\cL_j).
\]
This function and $\PiS$ are continuous on $s>1$, $h\ge0$ by locally
uniform summability over all integers, independently of the competing set.

\begin{proof}[Conclusion of the proof of Theorem~\ref{family}]
For $k=1$ the case $s<1$ follows from Section~\ref{lower},
and $s=1$ follows from Theorem~\ref{thm} and the support equivalence.
For $s>1$ apply Corollary~\ref{crossing} and that equivalence.
For $1<s<\tau$, the continuous difference $\CS-\PiS$ is strictly
negative below $H(s)$ and strictly positive above it.

These strict signs give continuity of the root by bracketing. Increasing $s$
at the root also gives a strictly decreasing multiplier, so $H$ is strictly
increasing. If $h>\hs$, a finite support violation exists at $s=1$ by
\eqref{support} and Theorem~\ref{thm}. It persists just to the right,
so $H(1+)=\hs$. At $s=\tau$ and any fixed finite $h$ the composite maximum
is strictly smaller than the prime sum. Continuity gives $H(\tau-)=\infty$.

At a permitted point with $k=1$ the only maximizing truncation in \eqref{cut} is
the set of all primes through $x$. Indeed any other tied truncation can
be extended by the primes above $x$, giving either a proper subset of
the primes or a forbidden mixed optimizer. For $s=1$ use uniqueness from
Theorem~\ref{thm}. The strict finite comparison for $k\ge2$
was proved in Section~\ref{sec:k}. This completes the proof.
\end{proof}

In particular at $H(s)$ an infinite tie coexists with strict comparisons
against every distinct finite truncation.

\subsection{The semiprime range}
For $\sigma\le s<\tau$, $H(s)$ is the unique positive solution of
\begin{equation}\label{semis}
 \sum_{p\le q}\frac{(pq)^{-s}}{h+\log(pq)}
 =\sum_p\frac{p^{-s}}{h+\log p}.
\end{equation}
This follows from Lemma~\ref{compress}. The only maximizers at this
crossing are the primes and the full semiprime layer.
The following strict brackets come from the integral in Appendix~\ref{cert}.
\begin{center}
\begin{tabular}{@{}ccccc@{}}\toprule
$s$&1.06&1.08&1.10&1.13\\\midrule
$H(s)$&$(6.49,6.50)$&$(10.42,10.43)$&$(18.37,18.38)$&$(89.44,89.45)$\\
\bottomrule\end{tabular}
\end{center}

\subsection{A finite test without a rank cutoff}
Corollary~\ref{crossing} is the direct formula. A finite graph gives an error bound using only integers up to $N$. Let $V_N$ contain the composites up to $N$, optionally dropping
ranks above $\max(2,J(s))$. Make left and right copies of each vertex. Give the
edge from the source to $v_L$ and the edge from $v_R$ to the sink
capacity $w(v)$. Add an edge $v_L\to u_R$ if $v$ properly divides $u$,
of capacity greater than $W(V_N)$, where $w=\wt$ and $W=\ww$.
If $c_N$ is the minimum cut capacity, put
\[
 C_N=W(V_N)-c_N,\quad
 \Pi_N=W(\PP\cap[2,N]),\quad
 E_N=\frac{N^{1-s}}{(s-1)(h+\log N)} .
\]
Then
\begin{equation}\label{certC}
 \big|(\CS-\PiS)-(C_N-\Pi_N)\big|\le E_N .
\end{equation}
Indeed the largest weight of a pair of subsets $L,R\subseteq V_N$ with
no proper divisibility from $L$ to $R$ is $2W(V_N)-c_N$ by taking the
left vertices on the source side and the right vertices on the sink side.
Since $L\cap R$ is an antichain, this is at most $W(V_N)$ plus the largest
antichain weight. Conversely, take $R$ to be the downward closure of any
antichain, and $L$ the complement of its strict downward closure. This
gives equality. Thus $C_N$ is precisely the finite composite maximum.
Both omitted tails are between zero and $E_N$, by Lemma~\ref{compress}
and the integral test. In particular the test works even without
calculating $J(s)$.

For $1<s<\tau$, one may use
\[
 H(s)=\sup\{h\in\mathbb Q_{\ge0}:\ \Pi_N-C_N>E_N\text{ for some }N\}.
\]
Reversing the two finite sums and taking the infimum gives the same number.
For $s$ given to arbitrary precision, the next paragraph gives an initial
bracket. Test the two interior trisection points in parallel, increasing
$N$ and precision until one strict sign is certified. At least one point is
off the boundary. Rounding each weight outwards to within $N^{-2}$ costs
at most $1/N$ in each finite maximum, since every candidate has at most
$N$ terms. The graph has polynomial size in $N$. Convergence can be slow
near $s=1$.

\paragraph{A bracket from the endpoints.}
Put $b=\log2$ and $f(h)=b^{-1}\log((h+2b)/(h+b))$. We have
\begin{equation}\label{bracketH}
 \frac{b}{\exp(b(f(\hs)+1-s))-1}-b < H(s)
 <\frac{b}{\exp(b(\tau-s))-1}-b .
\end{equation}
Set $H(1)=\hs$, $H(\tau)=\infty$ and $f(\infty)=0$. For $1\le s<s'\le\tau$
we claim $f(H(s))-f(H(s'))>s'-s$. Taking either endpoint and inverting
the decreasing function $f$ gives \eqref{bracketH}.

To see this, take a composite set tying the primes at $s'$,
using the pure semiprime sum at $\tau$. To transfer from $s$ to $s'$
on this boundary the multiplier at $n=e^x$ is
\[
 r(x)=e^{-(s'-s)x}\frac{x+H(s)}{x+H(s')},
\]
where we omit the denominator at $\tau$. Its logarithm is strictly
concave. If $s'-s\ge f(H(s))-f(H(s'))$, then $r(b)\ge r(2b)$.
Thus $r$ decreases strictly from $2b$ onwards, and $r(\log3)>r(2b)$.
Temporarily use $r(2b)$ at both 2 and 3. The resulting multiplier is
nonincreasing, so the primes still win by Lemma~\ref{transfer}.
Restoring the actual multipliers gives a strict gain for the primes
against the tying composite set, a contradiction.

\paragraph{Separation from the crossing.}
Put $H=H(s)$. For any composite
antichain $B$, the cutoff difference at $H$ is at least $w_{s,H}(2)$
on $2\le x<4$. Transfer with $(H+\log x)/(h+\log x)$, using an optimizer
at $h$ for $h<H$ and a tying composite set at $H$ for $h>H$.
In the latter case the multiplier increases and the sign reverses
because the limiting difference at $H$ is zero. This gives
\begin{equation}\label{margin}
 |\CS-\PiS|\ \ge\
 \frac{w_{s,H}(2)\,b\,|h-H|}{(h+b)(h+2b)} .
\end{equation}
The same observation proves that the derivative with respect to $h$
of the left side of \eqref{semis} minus its right side is positive at a root.
Thus $H$ is real analytic on $(\sigma,\tau)$ by local normal convergence
and the implicit function theorem. The bound on $f(H(s))-f(H(s'))$
also gives $H'(s)\ge(H(s)+b)(H(s)+2b)$ there.

\subsection{The pole at the power threshold}
\begin{proposition}\label{rightprop}

As $s\uparrow\tau$,
\begin{equation}\label{right}
 H(s)=\frac{1}{\tau-s}-\frac{D_2}{2D_1}+O(\tau-s),\qquad
 D_i=\sum_{\Om(n)=2}\frac{\log^i n}{n^\tau}
       -\sum_p\frac{\log^i p}{p^\tau}>0\quad(i=1,2).
\end{equation}
\end{proposition}
\begin{proof}
At the right end let $u=1/H(s)$ and $\delta=\tau-s$.
The prime minus semiprime partial sums at $\tau$ are nonnegative by
the pure power comparison above and the support argument, and positive on $[2,4)$.
The totals agree. Partial summation with the increasing functions $\log^i x$
gives $D_i>0$ (the boundary terms vanish by the power tail).
In \eqref{semis} multiply by $H(s)$ and expand
$e^{\delta L}/(1+uL)$, $L=\log n$. This gives
\[
 0=D_1(\delta-u)+D_2(\delta^2/2-\delta u+u^2)+O((\delta+u)^3).
\]
Taylor remainders are summable uniformly by comparison with
$n^{-(1+\tau)/2}(1+\log^3 n)$ for small $\delta,u\ge0$.
First $u\sim\delta$, then $u=\delta+(D_2/(2D_1))\delta^2+O(\delta^3)$.
This proves \eqref{right}.
\end{proof}

\section{Which layers meet the primes near exponent one?}
\label{endpoint}
The reduction to whole layers makes it possible to locate the maximizing
composite ranks near the Farhi threshold. The integrality of the rank
affects even the leading term of the displacement.

By Theorem~\ref{thm}, $W_{1,h_*}(\cL_j)<1$ for each $j\ge2$.
The deficit tends to zero, whereas the cost of raising the exponent
eventually grows with rank in the range of interest. We balance these
two costs and then minimize over the integers.

\begin{theorem}\label{endpointthm}
Let $\epsilon\downarrow0$, $s=1+\epsilon$, $T=\log(1/\epsilon)$ and
$b=\log2$. Define $y>1$ by $y-1=\log(2y)$ and put
\[
 c=\frac{5}{2(y-1)},\qquad z_*=\frac1y,\qquad
 R_T=\frac{T}{y}+c\log T,\qquad
 B_T=e^{-bT/y} T^{2-bc}.
\]
Every composite layer tying the primes at $h=H(1+\epsilon)$ has rank
$j=R_T+O(1)$. In addition,
\begin{equation}\label{period}
 H(1+\epsilon)-h_*=
 \frac{B_T}{d_*}\big(\Phi(R_T)+o(1)\big),\qquad
 d_*=\sum_p\frac{1}{p(\log p+h_*)^2},
\end{equation}
where $\Phi$ is a positive, nonconstant, continuous function of period one.
More explicitly, with $P_o=G(2,0)$ from Section~\ref{sec:small} for $m=3$,
\[
 D(z)=\prod_p\frac{(1-1/p)^z}{1-z/p},\quad
 A=\frac{bP_o}{4y^2},\quad C=\frac{D(z_*)}{(1-z_*)\sqrt{2\pi z_*}}.
\]
Then
\[
 \Phi(v)=\min_{j\in\mathbb Z}\{A\,2^{v-j}+C\, y^{j-v}\}.
\]
\end{theorem}
\begin{proof}
Write $h=H(s)$, so $h\to h_*$ by Theorem~\ref{family}.

\paragraph{The cost of a finite rank.}
We need the leading term of the translated layer deficit, uniformly for
$h$ near $h_*$. Gorodetsky, Lichtman and Wong \cite{GLW} obtained the
unshifted leading term. We derive the estimate from the odd layers,
using the same Euler factor that enters Theorem~\ref{thm:layers}.
For every $v\ge h_*/2$ the odd-layer
formula \eqref{tail} with shift $v$ holds with
$E_i=O((1+v)^{\rho-1}\rho^{-i})$, $\rho=2.8$.
To check this dependence on $v$, write $G(z,t)=e^{-vt}G_0(z,t)$.
The first two derivatives of $G_0$ are uniformly bounded on
$|z|\le\rho$, $0\le t\le1$ by the same estimates.
After constant and linear terms are subtracted the remainder is
$O((1+v)^2t^2)$ up to $t=(1+v)^{-1}$ and $O((1+v)t)$ thereafter.
Integrating these against $t^{-\rho}$ gives $O((1+v)^{\rho-1})$.
The pole subtractions cost $O(1+v)$ on the circle, and the large-$t$
integral is uniformly bounded.

Splitting by the exact power $2^i$ and writing $U$ for the odd layers gives
\begin{align*}
 W_{1,h}(\cL_j)
 &=\sum_{i=0}^j 2^{-i}U_{j-i}(1,h+ib)\\
 &=1-2^{-j-1}+P_o2^{-j-1}\sum_{i=0}^j(X_3-h-ib)
     +O\big((1+j)^{\rho-1}2^{-j}\big).
\end{align*}
Indeed the errors sum by the geometric factor $(2/\rho)^{j-i}$.
Thus
\begin{equation}\label{finitecost}
 1-W_{1,h}(\cL_j)\sim (bP_o/4)j^2 2^{-j}.
\end{equation}

\paragraph{The cost of raising the exponent.}
Changing the lower limit of integration gives exactly
\[
 W_{1+\epsilon,h}(\cL_j)=e^{h\epsilon}
 \left(W_{1,h}(\cL_j)-I_j\right),\qquad
 I_j=\int_0^\epsilon e^{-ht}P_j(1+t)\,dt .
\]
For $j=R_T+O(1)$ we claim
\begin{equation}\label{expcost}
 I_j\sim\frac{D(z_*)}{1-z_*}\,\frac{e^{-T}T^j}{j!}.
\end{equation}
For $x\ge T$ expand
\[
 \sum_{j\ge0}P_j(1+e^{-x})z^j=e^{xz}D_x(z).
\]
Here $D_x(z)\to D(z)$ uniformly on $|z|\le1$ by the zeta factorization
in Section~\ref{sec:small}, now with all primes and zero shift.
In particular the Taylor coefficients $d_i(x)$ of $D_x$ are uniformly
bounded. Extracting coefficients gives
\[
 \frac{j!P_j(1+e^{-x})}{x^j}=
 \sum_{i=0}^j d_i(x)\frac{j(j-1)\cdots(j-i+1)}{x^i}.
\]
The terms are bounded by a constant times $\theta^i$ for any fixed
$z_*<\theta<1$ and large $T$. At $x=T+u$ for fixed $u\ge0$ the sum
therefore tends to $D(z_*)$. In $I_j$ substitute $t=e^{-(T+u)}$.
After division by $e^{-T}T^j/j!$ the remaining factors
$e^{-ht}e^{-u}(1+u/T)^j$ tend to $e^{-(1-z_*)u}$ and are bounded by
$e^{-(1-\theta)u}$. Dominated convergence proves \eqref{expcost}.

By Stirling's formula, uniformly for bounded $v=j-R_T$,
\[
 \frac{e^{-T}T^j}{j!}=
 \frac{B_T}{\sqrt{2\pi z_*}}\big(y^v+o(1)\big).
\]
Indeed the exponent $-T+j(1+\log(T/j))$ at $j=T/y$ equals $-bT/y$,
its derivative there is $\log y$, and $c\log y-1/2=2-bc$.
Together with \eqref{finitecost}, \eqref{expcost} and $\epsilon=o(B_T)$
this gives
\begin{equation}\label{profile}
 \frac{1-W_{1+\epsilon,h}(\cL_j)}{B_T}
 = A\,2^{-v}+C\,y^v+o(1).
\end{equation}

\paragraph{Why distant ranks cannot win.}
A nearest integer to $R_T$ has deficit $O(B_T)$ by \eqref{profile}.
Every fixed composite rank has a positive limiting deficit by strictness
at $h_*$. Thus the rank of a winning composite layer tends to infinity.
Since raising the exponent decreases the weight, \eqref{finitecost}
and eventual decrease of $j^2 2^{-j}$ exclude $j\le R_T-K$ for
a sufficiently large fixed $K$. Indeed the deficit at that scale is
bounded below by a constant times $2^K B_T$.

For the other side, $\sum_p p^{-1-e^{-x}}\ge x-C_0$ for some fixed
$C_0>0$ by the Euler product, since the prime power terms beyond
first order are bounded. Expanding the $j$th power of the prime sum
gives $P_j(1+e^{-x})\ge(x-C_0)^j/j!$ for $x\ge T>C_0$.
Consequently
\[
 I_j\ge e^{-h\epsilon-C_0}\int_{T-C_0}^\infty
                   e^{-u}\frac{u^j}{j!}\,du .
\]
The integral increases with integer $j$ by integration by parts.
At $j=\lceil R_T+K\rceil$ its first unit interval already gives a
lower bound by a constant times $B_T y^K$, by the same Stirling estimate
and $(1-C_0/T)^j\to e^{-C_0/y}$. The constant is independent of fixed
$K$ for all sufficiently large $T$ depending on $K$.
Since $W_{1,h}(\cL_j)\le1$ for every composite rank,
$1-W_{1+\epsilon,h}(\cL_j)\ge I_j-O(\epsilon)$.
This excludes all $j\ge R_T+K$ for sufficiently large $K$.

\paragraph{Taking the minimum.}
The profile tends to infinity in both directions, so its minimum
over integers also uses only bounded offsets. Hence the least composite
deficit is $B_T(\Phi(R_T)+o(1))$. The function $\Phi$ is continuous and
periodic by local finiteness and reindexing. The profile in a real offset
is positive and strictly convex with a unique minimum. Some translates
of the integer lattice contain that point, while others miss it,
so $\Phi$ is nonconstant.

At the tie the prime deficit equals this least composite deficit.
The difference of the prime sums at exponents $1$ and $1+\epsilon$
is $O(\epsilon T)$ uniformly in $h\ge0$. For $\log p\le1/\epsilon$
bound the difference by $\epsilon/p$ per term, and for the rest by
$1/(p\log p)$. Partial summation with $\pi(x)\ll x/\log x$ gives
the claimed order, which is $o(B_T)$.
Finally $1-W_{1,h}(\cL_1)\sim d_*(h-h_*)$ by termwise
differentiation at $h_*$. This proves \eqref{period}.
\end{proof}

\section{Large minimum and sharp corrections}\label{sec:minimum}
We return to ordinary primitive sets at $s=1$. At a fixed shift,
high layers approach mass one. How far can we increase each summand
while keeping every set of sufficiently large minimum strictly below one?
We give the optimum constant and then determine the next threshold.
Erd\H{o}s, S\'ark\"ozy and
Szemer\'edi \cite[eq.~(20)]{ESS} asked whether
\[
 S(X):=\sup_{\substack{A\subset[X,\infty)\\ A\ {\rm primitive}}}
 F_0(A)\le 1+o(1).
\]
Alexeev, Barreto, Li, Lichtman, Price, Shah, Tang and Tao
\cite[Theorem 1.1]{A} proved $S(X)\le 1+O(1/\log X)$.
Their Remark 4.1 reports N.~Sothanaphan's refinement to
$1+\gamma/\log X+O(1/\log^2 X)$ and suggests further improvement.
Kim \cite[Theorem~1.1]{kim} obtains the sharp integer cutoff $9$ for the
ordinary sum and bounds the deficit using weighted sums over the set
and its multiples. We determine the sharp coefficients of a growing
correction to the summand, including the threshold for the next-order term.

Write $b=\log 2$, let $\gamma$ denote Euler's constant and put
\begin{equation}\label{eq:constants}
  \kappa=\gamma+b,\qquad
  S_o=\sum_{p>2}\frac{\log p}{(p-1)(p-2)},\qquad
  C_*=-2\kappa+2S_o-3b-2b\log(2b),
\end{equation}
where $p$ runs over primes.
For $L=\log n>1$, $Y=\log L$, define
\[
  \omega_C(n)=\frac1{nL}+
   \frac{2b(Y-\log Y)+C}{nL^2}.
\]

\begin{theorem}\label{thm:main}
For all sufficiently large $X$ and all primitive $A\subset[X,\infty)$,
\[
    \sum_{n\in A} \omega_{C_*}(n)<1.
\]
For every $C>C_*$ there are arbitrarily large integers $k$ with
$\sum_{\Om(n)=k} \omega_C(n)>1$.
\end{theorem}

\begin{corollary}\label{cor:exact}
For all sufficiently large $X$ one has $S(X)=1$, and no primitive
set attains the supremum. For the ordinary sum one can take $X=1000$, even with $\log n$
replaced by $\log n-0.01$. The same conclusion about the supremum
holds for all sufficiently large $X$ for the weights $\omega_C$ for
every fixed $C\le C_*$.
\end{corollary}
\begin{proof}
For sufficiently large $X$ the upper bounds follow by comparison.
The explicit bound for $X=1000$ is proved in Appendix~\ref{cutoff}.
The primitive layers
$\cL_k$ lie in $[2^k,\infty)$ and $F_0(\cL_k)\to1$
by \cite{GLW,K}. Alternatively, the second part of Theorem~\ref{thm:main}
alone gives the lower bounds, since $n(\log n)\omega_C(n)\to1$ uniformly
on $\cL_k$ as $k\to\infty$.
\end{proof}

Theorem~\ref{thm:layers} gives a more precise converse. In the
supercritical case $C>C_*$ every sufficiently high layer violates
the inequality. At the endpoint the deficit on the $k$th layer has
order $2^{-k}(\log k)^2$. At the next scale,
Theorem~\ref{thm:next} shows that one can further add
$D\log Y/(nL^2Y)$ exactly when $D<4b$.

\subsection{The role of the prime two}
We again construct a process on divisibility chains. This time it
is convenient to count exits from states instead of entrances.
A finite differentiation argument in
Section~\ref{sec:short} gives the required inequality directly. Modifying
only finitely many tails of the exponent of $2$ already proves
$S(X)=1$ eventually. To find the sharp correction, we must also account
for the other primes.
In the layer generating function the factor $(1-z/2^{1+t})^{-1}$
becomes singular at $(z,t)=(2,0)$. In the proof of the upper bound, the odd-prime correction
in \eqref{eq:d} contains a factor $1/(p-2)$, so it cannot apply at $2$. We instead solve a differential equation in
the scaled exponent $x=t v_2(n)\log 2$ and correct its discrete
difference. This gives both iterated logarithms in the theorem.
The odd primes contribute the convergent series in \eqref{eq:constants}.

\subsection{A product inequality and the exact tail bound}\label{sec:short}
We now turn to Theorem~\ref{thm:main}. The parameter $t$ again
decreases toward zero. The exponents need no longer be geometric.
The expression $J_t(n)$ below measures the probability per unit time
of leaving $n$ by increasing one exponent. For the upper bound it
suffices to integrate over a short interval at zero.

For each prime $p$ let $T_{p,j}(t)$, $j\ge0$, be tails of a probability
distribution on $\{0,1,\dots\}$ for $0<t\le\delta$. Thus $T_{p,0}=1$,
$T_{p,j}\downarrow0$ as $j\to\infty$, and we write
\[
 q_{p,j}=T_{p,j}-T_{p,j+1}>0,\qquad u_{p,j}=-T'_{p,j+1}.
\]
Suppose that the tails are locally absolutely continuous and
nonincreasing in $t$, so that $u_{p,j}\ge0$ almost everywhere.
For $h_p=v_p(n)$ put
\begin{equation}\label{eq:flux}
 Q_t(n)=\prod_p q_{p,h_p},\qquad
 J_t(n)=Q_t(n)\sum_p\frac{u_{p,h_p}}{q_{p,h_p}}.
\end{equation}
\begin{lemma}\label{lem:flux}
Suppose that for each $n$ the product in \eqref{eq:flux} is positive
and the sum finite for almost every $t\in(0,\delta]$.
Then for every primitive set $A$,
$\sum_{n\in A}\int_0^\delta J_t(n)\dd\le1$.
\end{lemma}
\begin{proof}
Take $A$ finite and restrict the primes to a finite set containing
all prime divisors of its members. In the resulting exponent lattice
let $D$ be the finite set of divisors of members of $A$. Differentiate
the product measure of $D$ with respect to $t$. Since
$q'_{p,j}=u_{p,j}-u_{p,j-1}$ with $u_{p,-1}=0$, adjacent terms cancel.
The remaining sum is over $n\in D$ and primes $p$ for which $pn\notin D$.
Each term is $Q_t(n)u_{p,h_p}/q_{p,h_p}$. All terms are nonnegative
and every $n\in A$ contributes a term for every prime under consideration, by maximality.
Integrating from $\ep$ to $\delta$ gives an upper bound of $1$.
Pass to all primes by Fatou's lemma and let $\ep\downarrow0$.
Taking the supremum over finite subsets proves the assertion.
\end{proof}

\subsection{The exact tail bound}
To prove Corollary~\ref{cor:exact} for $F_0$ one can keep the usual zeta distribution
at every odd prime. This also illustrates the freedom to redistribute
mass among powers of $2$. Use the normalization $W=W_1/2$, so
\begin{equation}\label{eq:W}
 Z(t)=(1-2^{-1-t})\zeta(1+t),\qquad
 W(t)=\frac1{2Z(t)}=t-\kappa t^2+O(t^3).
\end{equation}
Use $T_{p,h}=p^{-h(1+t)}$ for $p>2$. For $e\ge0$ set
\[
 r_e=\frac{b}{2}e(13-e)_+,\qquad
 B_e=1-\tfrac12t r_e,\qquad T_{2,e}=2^{-e} B_e,
\]
where $s_+=\max(s,0)$. Take $\delta$ sufficiently small that all
$B_e>1/2$. If $n=2^e m$ with $m$ odd and $l=\log m$, then
\begin{equation}\label{eq:simpleflux}
 nJ_t(n)\ \ge\ \exp(-lt)
 \{ W'(t)(2B_e-B_{e+1})-W(t)B'_{e+1}\}.
\end{equation}
Indeed the sum of the odd rates in \eqref{eq:flux} is at least
$\sum_{p>2}(\log p)/(p^{1+t}-1)=W'/W$.
The integral on the right is
\[
 \frac1l+\frac{r_{e+1}-r_e-2\kappa}{l^2}+O(l^{-3})
 \qquad(l\to\infty).
\]
For $e\le12$ we have $r_{e+1}-r_e+eb=6b>2\kappa$.
For $e\ge13$ the right side of \eqref{eq:simpleflux} is
$\exp(-lt) W'(t)$, independent of $e$. Its integral exceeds
$1/(l+13b)$ once $l$ is large. For bounded $l$ the integral is
bounded below by a positive constant, which suffices as $e\to\infty$.
Thus $n\int_0^\delta J_t(n)\dd>1/\log n$ for all sufficiently large
$n$. Apply Lemma~\ref{lem:flux} and the layer lower bound.
Replacing $13$ by any sufficiently large fixed integer gives the
same upper bound for the summands $1/[n(\log n-a)]$ with any fixed
real $a$.

\section{The local corrections}\label{sec:local}
\subsection{The exponent of two}\label{sec:two}
We now prove Theorem~\ref{thm:main}. We use $H=\log(1/t)$ throughout and
take $\delta>0$ sufficiently small. All estimates as $t\downarrow0$
are uniform in the exponents under the indicated restrictions.
Write $e=v_2(n)$ and $x=bet$. In this section $e$ is an integer
index and we use $\exp$ for the exponential function where needed.

As in \eqref{eq:simpleflux}, let $T_{2,e}=2^{-e}B_e(t)$ and write
\[
 C_e=2B_e-B_{e+1},\qquad D_e=W'C_e-W B'_{e+1}.
\]
The leading expression is $C_e-tB'_{e+1}$. Substituting a function
$F(x)$ for $B_e$ and ignoring the shift $e\mapsto e+1$ suggests
$F-xF'=\exp(-x)$. We use the bounded solution and a correction $G$,
defined by
\begin{align}
 F(x)&=\int_1^\infty \exp(-xu)\frac{du}{u^2},\qquad
 E(x)=\int_x^\infty\frac{\exp(-u)}u\,du, \nonumber\\
 G(e,H)&=(e+2H)\log(e+2H)-e\log e-2H\log(2H),\label{eq:G}\\
 B_e(t)&= F(x)+bt\exp(-x)G(e,H).\label{eq:B}
\end{align}
Here $0\log0=0$. For $x>0$ we have $F'=-E$ and
$F-xF'=\exp(-x)$. At zero we use $xE(x)\to0$. Also
\begin{equation}\label{eq:Gident}
 G_H(e,H)=2\log(1+e/(2H)),\qquad
 G(e+1,H)-G(e,H)=\int_e^{e+1}\log(1+2H/u)\,du.
\end{equation}
In particular $G$ is increasing and concave in $e$.
Define the constant and error allowance
\[
 \beta_0=-2\kappa-b(1+2\gamma+2\log(2b)),\qquad
 R(x,H)=\tfrac14 H^2\min(x,1)\,{\bf1}_{x\ge H^{-4}}.
\]

\begin{lemma}\label{lem:two}
The tails \eqref{eq:B} satisfy the hypotheses of Lemma~\ref{lem:flux}.
For $e\le t^{-2}/b$ one has
\begin{align}
 \exp(x) C_e &\le 1+O(tH^2),\label{eq:Cup}\\
 \exp(x) C_e &\ge 1-O\bigl(\min\{1,x(1+|\log x|)\}\bigr),
                    \label{eq:Clo}\\
 \exp(x)D_e &\ge 1+t\left\{2b(H-\log H)+\beta_0+
                            R(x,H)-O(H^{-2})\right\}.\label{eq:D}
\end{align}
At $x=0$ the error in \eqref{eq:Clo} is interpreted as zero.
\end{lemma}

\begin{proof}
First, $B_0=1$. For $e\ge1$ the concavity of $G$ gives
$G(e+1,H)\le2G(e,H)$, so $C_e\ge F(x)>0$. We check monotonicity in
$t$. Direct differentiation gives
\[
 t B'_e=-xE(x)+bt\exp(-x)\bigl((1-x)G(e,H)-G_H(e,H)\bigr).
\]
This is nonpositive for $x\ge1$. For $0<x<1$ it suffices to have
$G(e,H)/e\le\exp(x)E(x)$. The identity
\[
 \exp(x)E(x)=\int_0^\infty\frac{\exp(-u)}{x+u}\,du
 \ge-\gamma-\log x
\]
follows for the inequality by differentiating
$\exp(x)E(x)+\log x$ and using its limit $-\gamma$ at zero.
For $1\le e\le H^2$ the right side of the desired comparison is at
least $H-O(\log H)$, while
\[
 G(e,H)/e=\log(1+2H/e)+(2H/e)\log(1+e/(2H))
 \le \log(1+2H)+1.
\]
For $e>H^2$ the same quotient is $O((\log H)/H)$ by concavity,
and the integral is bounded below by its value at $1$.
Thus $B_e$ is nonincreasing and $0<B_e\le1$ by its limit at zero.
This proves the tail conditions, including $C_0\ge1$.

For $e\le t^{-2}/b$ we have $G(e+1,H)=O(H^2)$.
Put $y=x+bt$. Since $E$ is decreasing,
$\exp(x)(F(x)-F(y))=O(tH)$, using
$\int_0^{bt} E(u)\,du=O(tH)$ for $x\le1$ and
$\exp(x) E(x)\le 1/x$ for $x>1$. Together with
$\exp(x)F(x)=1-x\exp(x)E(x)$ and $C_e\ge F(x)$, this proves
\eqref{eq:Cup}--\eqref{eq:Clo}.

For the sharper estimate write $M_e=C_e-t B'_{e+1}$.
The contribution of $F$ to $M_e$ is
\begin{align*}
 &2F(x)-F(y)-yF'(y)
 =\exp(-x)+\int_x^y(2E(v)-\exp(-v))\,dv\\
 &\qquad\ge\exp(-x)+bt\exp(-y)
  \left(2H-2\log b-2\gamma
       -2\int_e^{e+1}\log u\,du-\exp(bt)\right).
\end{align*}
Here $E(v)\ge \exp(-y)(-\gamma-\log v)$ even when the latter
quantity is negative. The contribution of $G$, divided by
$bt\exp(-y)$, is exactly
\[
 G_H(e+1,H)-2\bigl(G(e+1,H)-G(e,H)\bigr)
 +yG(e+1,H)+2(\exp(bt)-1)G(e,H).
\]
By \eqref{eq:Gident} the first two terms, combined with
$-2\int_e^{e+1}\log u\,du$, give at least $-2\log(2H)$.
Indeed $\log(u+2H)\le\log(e+1+2H)$ on the interval.
When $x\ge H^{-4}$, we also have
\[
  G(e+1,H)\ge2H\log\bigl(1+(e+1)/(2H)\bigr)\ge H^2
\]
for large $H$. As $b>1/2$, these inequalities give
\[
 \exp(x)M_e\ge
 1+t\{2b(H-\log H)+\beta_0+2\kappa+R(x,H)-O(tH)\}.
\]
Finally $D_e=(W/t)M_e+(W'-W/t) C_e$. Since
$W/t=1-\kappa t+O(t^2)$ and $W'-W/t=-\kappa t+O(t^2)$,
\eqref{eq:Cup} gives \eqref{eq:D}. The bound $R(x,H)\ll H^2$
keeps the error uniform.
\end{proof}

\subsection{The odd prime exponents}
Using the unmodified odd zeta law would give $\beta_0$ in
\eqref{eq:D}. We need an additional $2S_o$. For an odd prime $p$,
write $\ell=\log p$ and $r=p^{-1-t}$. We suppress $p$ in subscripts
when working with one prime. Define
\begin{equation}\label{eq:d}
 \delta_p=\frac{\ell}{p-2},\qquad
 a_h=\frac{\ell}{p^2}\frac{(p/2)^h}{(H+1+h)^3},\qquad
 d_h=(h\delta_p-a_h)_+,\qquad
 T_{p,h}=r^h(1-td_h).
\end{equation}
A dot denotes differentiation in $H$ with $p,h$ fixed. We use the
values away from the countable set of breakpoints. The subtraction
of $a_h$ makes $d_h$ vanish for large $h$. Its denominator also
accounts for the derivative $\dot d_h$ in the rate.

\begin{lemma}\label{lem:oddlocal}
The tails in \eqref{eq:d} satisfy the hypotheses of
Lemma~\ref{lem:flux}. For $M=\lceil 100\log H\rceil$ we have
$d_h=0$ when $h\ge M$, and, putting $h'=\min(h,M)$,
\begin{equation}\label{eq:rec}
 \frac{h'\ell-pd_h+2d_{h+1}-\dot d_{h+1}}{p-1}
 \ \ge\ \frac{2\ell}{(p-1)(p-2)}-
                  O\left(\frac{\ell}{p^2H^3}\right).
\end{equation}
\end{lemma}
\begin{proof}
For $h\ge1$,
\[
 \frac{a_h}{h\delta_p}
  =\frac{(p-2)p^{h-2}}{2^h h(H+1+h)^3}
  \ \ge\ \frac{(3/2)^h}{9h(H+1+h)^3}.
\]
The last expression exceeds $1$ for $h\ge M$ and large $H$.
It follows that $0\le d_h\le M\delta_p=O(\log H)$ and
$0\le\dot d_h\le3h\delta_p/(H+1+h)$ on the active range.
The tails therefore decrease strictly with $h$. For $h\ge1$,
\[
 -T'_{p,h}=r^h\{h\ell(1-td_h)+d_h-\dot d_h\}\ge0.
\]
They are locally absolutely continuous and $d_0=0$.

At $h=0$, $d_1=\delta_p-a_1>0$, so the loss in \eqref{eq:rec}
is $(2a_1+\dot d_1)/(p-1)\ll\ell/(p^2 H^3)$.
For $h\ge1$ with $d_h>0$ substitute $d_h=h\delta_p-a_h$
and $d_{h+1}\ge(h+1)\delta_p-a_{h+1}$. The linear terms give the
claimed main term, and the remaining numerator is at least
\[
 p a_h-2a_{h+1}-\frac{3a_{h+1}}{H+2+h}\ \ge\ 0,
\]
by $p a_h/(2a_{h+1})=(1+1/(H+1+h))^3$.
If $h\ge1$ and $d_h=0$ then $d_{h+1}=0$ as well. Indeed the ratio
$a_{h+1}/a_h=(p/2)(1-1/(H+2+h))^3$ exceeds $(h+1)/h$ for
$p\ge5$ or $h\ge3$ once $H$ is large. For $p=3$ both $d_1$ and
$d_2$ are positive. Whenever $h\ge1$ and $d_h=0$ we therefore have $h'\ell\ge2\delta_p$.
\end{proof}
\subsection*{Uniform estimates for the product}
For the rest of the upper bound let $L=\log n$ and assume
\begin{equation}\label{eq:range}
 0<t\le\delta,\qquad L\le t^{-2}.
\end{equation}
For each odd prime write $h=h_p=v_p(n)$, put $h'=\min(h,M)$ as
above and define
\begin{equation}\label{eq:AB}
 A_p=\frac{p d_h-d_{h+1}}{p-1},\qquad
 V_p=\frac{h'\ell+d_{h+1}-\dot d_{h+1}}{p-1},\qquad
 A_o=\sum_{p>2}A_p,\quad V_o=\sum_{p>2}V_p.
\end{equation}
Thus $V_o-A_o\ge2S_o-O(H^{-3})$ by \eqref{eq:rec}. Set
\[
 c_p=\frac{q_{p,h}}{(1-r)r^h}=1-t\alpha_p,\quad
 \alpha_p=\frac{d_h-rd_{h+1}}{1-r},\qquad
 \cC=\prod_{p>2}c_p,\quad
 \cL=\sum_{p>2}\frac{u_{p,h}}{q_{p,h}}.
\]
All products and sums here and in \eqref{eq:flux} converge at $t>0$.
For example, all but finitely many primes have $h=0$, in which case
$1-q_{p,0}\le p^{-1-t}$ and $u_{p,0}\ll p^{-1-t}\log p$.

\begin{lemma}\label{lem:oddprod}
Uniformly in \eqref{eq:range},
\begin{align}
 \sum_{p>2}(|A_p|+|V_p|)&\ll H\log H,\label{eq:size}\\
 \cC&=1-t A_o+O(t^2 H^5),\label{eq:prod}\\
 \cL&\ge W'/W+V_o-O(t H^5).\label{eq:rate}
\end{align}
\end{lemma}
\begin{proof}
For $j=1,2$ we use the bound
\begin{equation}\label{eq:mertens}
 \sum_{\substack{p\mid n\\p>2}} \frac{(\log p)^j}{p}\ll 1+H^j.
\end{equation}
Indeed $\sum_{p\le X}(\log p)/p\ll\log X$ follows from
$-\zeta'/\zeta(1+1/\log X)\ll\log X$ for $X\ge3$.
Take $X=\max(3,L)$. In the range $p>X$ use
$\sum_{p\mid n}\log p\le L$ and the decreasing function
$(\log u)^{j-1}/u$ for $u\ge3$.

For $h=0$ we have $|\alpha_p|+|A_p|+|V_p|\ll\ell/p^2$.
For $h\ge1$ the corresponding bound is $O(M\ell/p)$.
This proves \eqref{eq:size} and the same estimate for
$\sum|\alpha_p|$. Since $|r-1/p|\le t\ell/p$,
\[
 |\alpha_p-A_p|\ll t\ell (d_h+d_{h+1})/p
                 \ll tM\ell^2/p^2.
\]
Expanding the absolutely convergent product now gives \eqref{eq:prod}.

For each prime the excess of the rate over its value in the
unmodified geometric law at $h=0$ is
\[
 \frac{u_{p,h}}{q_{p,h}}-\frac{r\ell}{1-r}
 =\frac{r}{(1-r)c_p}
 \left\{h\ell+d_{h+1}-\dot d_{h+1}
             -t\ell((h+1)d_{h+1}-\alpha_p)\right\}.
\]
Replacing $h$ in the first term by $h'$ decreases this expression,
and $h$ may also be replaced by $h'$ in $(h+1)d_{h+1}$.
The resulting expression differs from $V_p$ by at most
\[
 O\left(t M^2\ell^2\left(\frac{{\bf1}_{h\ge1}}p+
                                    \frac1{p^2}\right)\right).
\]
Indeed $c_p^{-1}=1+O(t|\alpha_p|)$ and
$r/(1-r)=1/(p-1)+O(t\ell/p)$, and all terms involving
$d_{h+1},\dot d_{h+1}$ are $O(M\ell/p)$ before multiplication by
$h'+1$ or $\ell$. Sum using \eqref{eq:mertens} and
$\sum_{p>2}r\ell/(1-r)=W'/W$ to obtain \eqref{eq:rate}.
\end{proof}

\subsection{The endpoint upper bound}\label{sec:endpoint}
Put $\beta_*=\beta_0+2S_o$, so that $C_*=\beta_*-2b(1-\gamma)$.
For $n$ and $t$ in \eqref{eq:range} we claim that
\begin{equation}\label{eq:local}
 n J_t(n)\ge \exp(-Lt)
 \bigl[1+t\{2b(H-\log H)+\beta_*-O(H^{-2})\}\bigr].
\end{equation}
By \eqref{eq:flux}, $q_{2,e}=2^{-e-1}C_e$ and
$u_{2,e}=-2^{-e-1}B'_{e+1}$. Hence
\begin{equation}\label{eq:factor}
 n\exp(Lt)J_t(n)
 =\cC\exp(x)\bigl\{D_e+W C_e(\cL-W'/W)\bigr\}.
\end{equation}
Let $\rho(x)=\min\{1,x(1+|\log x|)\}$ and $\rho(0)=0$.
By \eqref{eq:Cup}--\eqref{eq:Clo} and Lemma~\ref{lem:oddprod},
\[
 \exp(x) W C_e(\cL-W'/W)
 \ge t\{V_o-O(\rho(x)H\log H)-O(tH^5)\}.
\]
Here $e\le L/b$ ensures the range of Lemma~\ref{lem:two}.
Inserting \eqref{eq:D} and \eqref{eq:prod} into \eqref{eq:factor}
gives a lower bound of
\[
 1+t\left\{2b(H-\log H)+\beta_0+V_o-A_o+R(x,H)
                  -O(\rho(x)H\log H)-O(H^{-2})\right\}.
\]
Products of errors are harmless since $tH^j=o(H^{-2})$
for every fixed $j$. When $x<H^{-4}$, $\rho(x)H\log H=O(H^{-2})$.
When $x\ge H^{-4}$, we have
$\rho(x)H\log H\ll\min(x,1)H(\log H)^2=o(R(x,H))$ uniformly.
The lower bound for $V_o-A_o$ after \eqref{eq:AB} proves
\eqref{eq:local}.

We record explicitly the passage from the parameter $t$ to logarithms.
For fixed $\beta$ write
\[
 U_\beta(L)=\int_0^\delta \exp(-Lt)
   \bigl[1+t\{2b(H-\log H)+\beta\}\bigr]\dd.
\]
For $Y=\log L\to\infty$,
\begin{equation}\label{eq:laplace}
 U_\beta(L)=\frac1L+\frac1{L^2}
 \left[2b(Y-\log Y)+\beta-2b(1-\gamma)
              +\frac{2b(1-\gamma)}Y+O(Y^{-2})\right].
\end{equation}
Indeed, on substituting $u=Lt$ one has $H=Y-\log u$.
For $L^{-1/2}\le u\le L^{1/2}$ expand
$\log H=\log Y-(\log u)/Y+O((\log u)^2/Y^2)$.
The discarded tails in the integral against $u\exp(-u)\,du$
contribute $O(Y^{-2})$, by exponential decay at infinity and
$\int_0^{L^{-1/2}}u(Y+|\log u|)\,du\ll Y/L$ at zero.
Now use $\Gamma'(2)=1-\gamma$.

For $L$ large we may integrate \eqref{eq:local} over
$0<t\le L^{-1/2}$. The discarded tail in $U_{\beta_*}(L)$ is
exponentially small in $\sqrt L$. In the retained range $H\ge Y/2$,
so the integrated error is $O(1/(L^2Y^2))$. Consequently
\[
 n\int_0^\delta J_t(n)\dd
 \ \ge\ n \omega_{C_*}(n)+
          \frac{2b(1-\gamma)+O(1/Y)}{L^2Y}.
\]
The last term is strictly positive for sufficiently large $n$.
Lemma~\ref{lem:flux} proves the first assertion of
Theorem~\ref{thm:main}.

\section{Sharpness from the layers}\label{sec:sharp}
We prove the obstruction on the scale of the full additive constant.
This requires more precision than the leading asymptotic of the
ordinary Erd\H{o}s sum on $\cL_k$. We use an Abel limit, which avoids
the need to extract a separate asymptotic for each $k$.

Let $s_k(\beta)=\sum_{\Om(n)=k} U_\beta(\log n)/n$ for $k\ge0$.
Take $\delta$ small enough that the integrand defining $U_\beta$
is positive. Put
\[
 P(z,t)=t^z\prod_{p>2}(1-zp^{-1-t})^{-1},\qquad
 P(z)=P(z,0),\qquad \Xi(z)=\partial_t\log P(z,0).
\]
The values at $0$ are defined by continuation. For $z$ in compact
subsets of $|z|<3$ and real $t\downarrow0$,
\[
 P(z,t)=P(z)\{1+\Xi(z)t+O(t^2)\},\quad
 P(1)=\tfrac12,\quad \Xi(2)=2\kappa-2S_o .
\]
To see this, factor off $(t Z(t))^z$. The remaining product has
factors $(1-p^{-1-t})^z/(1-zp^{-1-t})$. Its logarithm and its first
two $t$ derivatives converge normally by comparison with
$\sum_{p>2}(\log p)^2/p^2$, and logarithmic differentiation gives
$\Xi(z)=z\kappa+\sum_{p>2}z(\log p)(1/(p-1)-1/(p-z))$.

\begin{lemma}\label{lem:abel}
The series $D_\beta(z)=\sum_{k\ge0}(s_k(\beta)-1)z^k$ converges
for $|z|<2$, and
\[
 \lim_{z\uparrow2}(2-z)^2D_\beta(z)=2P(2)(\beta-\beta_*).
\]
\end{lemma}
\begin{proof}
For $|z|<1$, the Euler product and absolute convergence give, with
$T(t)=2b(H-\log H)+\beta$ and $d=1-z/2$,
\begin{align}
 D_\beta(z)
 &=\int_0^\delta t^{-z}
   \left(\frac{P(z,t)(1+tT(t))}{1-(z/2)\exp(-bt)}
                         -\frac{P(z)}d\right)\dd
       +\frac{P(z)\delta^{1-z}/d-1}{1-z}.\label{eq:cont}
\end{align}
The integral converges locally uniformly in $|z|<2$ since the
difference in parentheses is $O(t(1+H))$ on compact subsets.
The singularity at $z=1$ is removable. This proves the convergence
claim by the Taylor expansion at zero.

Now take $\lambda=2-z\downarrow0$ real, so $d=\lambda/2$, and put
$q=b(1-d)$. The last term in \eqref{eq:cont} is $O(1/d)$.
Replace the denominator inside the integral by $d+qt$ and the
numerator by $P(z)(1+t(T(t)+\Xi(z)))$. In the term linear in $t$,
replace the denominator further by $d$. The three errors are bounded,
up to constant factors, by
\[
 \int_0^\delta\frac{t^\lambda}{(d+t)^2}\dd,\quad
 \int_0^\delta\frac{t^\lambda(1+H)}{d+t}\dd,\quad
 \frac1d\int_0^\delta\frac{t^\lambda(1+H)}{d+t}\dd.
\]
Splitting at $d$ bounds these by $O(1/d)$, $O(\log^2(1/d))$
and $O(d^{-1}\log^2(1/d))$, respectively. All are $o(\lambda^{-2})$.
As $P(2)>0$ we obtain
\begin{align*}
 \frac{D_\beta(z)}{P(z)}
   &=-\frac{q}{d^2}\int_0^\delta
               \frac{t^{-1+\lambda}}{1+qt/d}\dd
     +\frac1d\int_0^\delta t^{-1+\lambda}(T(t)+\Xi(z))\dd
     +o(\lambda^{-2}).
\end{align*}
In the first integral extend the range to infinity at cost $O(d)$.
The beta integral gives
\[
 (d/q)^\lambda\frac{\pi}{\sin(\pi\lambda)}
       =\lambda^{-1}+\log(\lambda/(2b))+o(1).
\]
In the second integral change variables to $H=\log(1/t)$.
Extending the new range down to zero costs $O(1)$, giving
\[
 \frac{2b}{\lambda^2}+
 \frac{2b(\gamma+\log\lambda)+\beta+\Xi(2)}{\lambda}+O(1)
\]
by $\Gamma'(1)=-\gamma$. The terms in $\lambda^{-3}$ and
$\lambda^{-2}\log\lambda$ cancel. The coefficient of $\lambda^{-2}$
in $D_\beta(z)/P(z)$ equals
\[
 2b+4b(\log(2b)+\gamma)+2\beta+2\Xi(2)=2(\beta-\beta_*).
\]
This proves the lemma.
\end{proof}

If $C>C_*$ choose $\beta_*<\beta<C+2b(1-\gamma)$.
By Lemma~\ref{lem:abel}, $D_\beta(z)$ is unbounded above as
$z\uparrow2$. Thus $s_k(\beta)>1$ for infinitely many $k$, since
otherwise a fixed polynomial would bound the series from above on
$(0,2)$. By \eqref{eq:laplace}, $\omega_C(n)>U_\beta(\log n)/n$
for all sufficiently large $n$. Since $n\ge2^k$ on $\cL_k$,
this proves the second assertion of Theorem~\ref{thm:main}.
In particular, each failure can also be witnessed by a finite
primitive set, by taking a sufficiently long partial sum.

\subsection{Asymptotics on individual layers}\label{sec:layers}

The Abel argument proves sharpness without estimating any single
layer. Continuing the same generating function slightly past its
circle of convergence gives more precise information. In particular,
every sufficiently high layer violates the inequality when $C>C_*$.

\begin{theorem}\label{thm:layers}
Put $P_o=P(2)$, with the notation of Section~\ref{sec:sharp}.
This equals the constant $G(2,0)$ for $m=3$ in Theorem~\ref{endpointthm},
since $G(z,t)=e^{-ht}P(z,t)$ in that case.
For each fixed real $C$, as $k\to\infty$,
\begin{equation}\label{eq:weightedlayer}
 \frac{2^k}{P_o}\left(\sum_{n\in\cL_k}\omega_C(n)-1\right)
 =\frac{C-C_*}{2}k-2b(\log k)^2+O(\log k\log\log k).
\end{equation}
For the ordinary sum,
\begin{equation}\label{eq:plainlayer}
 \frac{2^k}{P_o}(F_0(\cL_k)-1)
 =-\tfrac b4 k^2+b k\log k+c k-b(\log k)^2+O(\log k),
\end{equation}
where
\[
 c=b\left(\log b+\gamma-\tfrac54+\frac{P'(2)}{P_o}\right)
       +\frac{\Xi(2)}2 .
\]
\end{theorem}
The first term of \eqref{eq:plainlayer} was obtained by
Gorodetsky, Lichtman and Wong \cite[Theorem~2]{GLW}.
Kucheriaviy \cite[Theorem~2]{K} obtained the $k\log k$ term
with remainder $O(k\sqrt{\log k})$ in this normalization.
At zero shift, the expansion of Martinevski \cite[Theorem~6.1]{ma}
also yields \eqref{eq:plainlayer}, with further terms. For a separate
study of monotonicity in $k$, see Padhi \cite{Padhi}.

\begin{proof}
We give the details of the singularity analysis, using the contour
method of Flajolet and Odlyzko \cite{FO}. Use a parameter
$\tau\in\{0,1\}$ and denote by $D^{(\tau)}$ the function in
\eqref{eq:cont} with $T(t)$ replaced by $\tau T(t)$, where
$T(t)=2b(H-\log H)+\beta$. For $\tau=1$ this is $D_\beta$.
Write $\lambda=2-z$, $d=\lambda/2$, $q=b(1-d)$ as before,
and let $R=\log(1/|\lambda|)$. Use principal logarithms.

Fix a sector $|\arg\lambda|\le3\pi/4$ near zero. We claim
\begin{align}
 \frac{D^{(\tau)}(z)}{P(z)}
 ={}&-\frac{4b(1-\tau)}{\lambda^3}
 +\frac{K_\tau-4b(1-\tau)\log\lambda}{\lambda^2}
 -\frac{2b(1+\tau)\log^2\lambda}{\lambda}
 +O\left(\frac{R(1+\tau\log R)}{|\lambda|}\right),\label{eq:sector}\\
 K_\tau={}&2b+4b\log(2b)+4\tau b\gamma+2\Xi(2)+2\tau\beta .
 \nonumber
\end{align}
Both denominators $1-(z/2)\exp(-bt)$ and $d+qt$ have
modulus comparable to $|d|+t$ in this sector. This follows by writing
them as $(1-\exp(-bt))+d\exp(-bt)$ and $bt+d(1-bt)$.
The first two replacements in the proof of Lemma~\ref{lem:abel}
give errors holomorphic in the punctured sector and bounded by
$O(1/|d|)$ and $O(R^2)$, respectively. Indeed, the error integrals
now have $t^{\Re\lambda}$ in the numerators, and converge locally
uniformly since $\Re\lambda>-1$. On $(0,|d|)$ scale by $|d|$ and
use $|d|^{\Re\lambda}=O(1)$. On $[|d|,\delta]$ the factor
$t^{\Re\lambda}$ is bounded.

Retain the third error as a separate term. Up to $O(1/|d|)$,
the quotient on the left in \eqref{eq:sector} equals
\begin{align}
 &-\frac{q}{d^2}(d/q)^\lambda\frac{\pi}{\sin\pi\lambda}
 +\frac1d\left\{\frac{2\tau b}{\lambda^2}
 +\frac{2\tau b(\gamma+\log\lambda)+\tau\beta+\Xi(2)}{\lambda}\right\}
 +J_\tau,\label{eq:retain}\\
 &\hspace{12mm}
 J_\tau=-\frac qd\int_0^\delta
                \frac{t^\lambda(\tau T(t)+\Xi(z))}{d+qt}\dd .
 \nonumber
\end{align}
These expressions furnish continuation from the overlap
$\Re\lambda>0$. For the first integral in Lemma~\ref{lem:abel},
the beta evaluation holds initially for positive real $\lambda$ and
then by continuation. The integral from $\delta$ to infinity is
holomorphic for small $|\lambda|$ and $O(|d|)$ before the prefactor
$q/d^2$. For the second integral, the finite interval removed in the
$H$ variable contributes an entire function of $\lambda$ locally,
and $\Xi(z)-\Xi(2)=O(\lambda)$. These observations justify
\eqref{eq:retain} throughout the sector. Away from $2$ on $|z|=2$,
\eqref{eq:cont} itself gives holomorphic continuation across the circle,
since $\Re z<2$ there.

In $J_\tau$ the part $t<|d|$ is $O(R/|d|)$.
On $[|d|,\delta]$ we may replace $q/(d+qt)$ by $1/t$ and
$t^\lambda$ by $1$, since the errors before integration are
$O(|d|/t^2)$ and $O(|\lambda|H)$ in these factors, respectively.
After integration and the prefactor $1/d$ these cost
$O(R/|d|+R^3)$. Thus
\[
 J_\tau=-\frac1d\int_{|d|}^\delta(\tau T(t)+\Xi(z))\frac{dt}{t}
       +O(R/|d|)
 =-\frac{2\tau b\log^2\lambda}{\lambda}
       +O\left(\frac{R(1+\tau\log R)}{|\lambda|}\right).
\]
Here $\log^2\lambda=R^2+O(R)$ in the sector.
In the first term of \eqref{eq:retain} we use
\[
 (d/q)^\lambda\frac{\pi}{\sin\pi\lambda}
 =\lambda^{-1}+\log(\lambda/(2b))
                      +\tfrac12\lambda\log^2\lambda+O(|\lambda|R).
\]
Expansion of \eqref{eq:retain} proves \eqref{eq:sector}.

We explain the coefficient bounds. For a function with the above
continuation and size $O(R(1+\tau\log R)/|\lambda|)$ near $2$,
its $k$th Taylor coefficient at zero is
$O(2^{-k}\log k(1+\tau\log\log k))$. In Cauchy's formula deform
the contour to follow a circle of radius slightly larger than $2$
except near $2$, where it follows the rays
$\arg\lambda=\pm 3\pi/4$ down to $|\lambda|=1/k$ and the arc
between them through positive real $\lambda$. The outer circle costs
exponentially less. On the rays $|z|^{-k-1}\ll2^{-k}\exp(-c_0 k|\lambda|)$
for an absolute $c_0>0$, and the integral of
$\exp(-c_0 k r)/r$ from $1/k$ to infinity is bounded.
The small arc has length $O(1/k)$ and $|z|^{-k-1}\ll2^{-k}$ there.
The estimates above hold in slightly larger sectors as well, so the
contour lies in the domain of continuation.

Multiply \eqref{eq:sector} by
$P(z)=P_o-\lambda P'(2)+O(\lambda^2)$ and extract coefficients.
In addition to the binomial series, one uses
\begin{align*}
 2^k[z^k]\frac{\log\lambda}{\lambda^2}
   &=\tfrac{k+1}4\bigl(\log 2+1-H_{k+1}\bigr),\\
 2^k[z^k]\frac{\log^2\lambda}{\lambda}
   &=\tfrac12\left((\log2-H_k)^2-\sum_{j=1}^k j^{-2}\right),
\end{align*}
where $H_k=\sum_{j=1}^k j^{-1}$. Both identities follow by
differentiating the series for $(2-z)^{-a}$ in $a$.
For $\tau=0$ these formulas give \eqref{eq:plainlayer} for the
integral cut off at $\delta$. Restoring $\int_\delta^\infty$
changes the layer sum by at most
\[
 \sum_{\Om(n)=k}\frac{n^{-1-\delta}}{\log n}
 \le\frac{2^{-k(1+\delta/2)}}{k b}
          \prod_p\left(1-2^{1+\delta/2}p^{-1-\delta}\right)^{-1}
 \qquad(k\ge1).
\]
For $\tau=1$, $K_1=2(\beta-\beta_*)$. We obtain
\eqref{eq:weightedlayer} for $s_k(\beta)$ with
$\beta=C+2b(1-\gamma)$.

It remains to check the passage from $s_k(\beta)$ to the stated
weights at the finer scale of \eqref{eq:weightedlayer}.
By \eqref{eq:laplace} the error per integer, multiplied by $n$, is
$O(1/(L^2\log L))$ for large $L$. This is bounded by a constant
times $V(L)=\int_0^\delta \exp(-Lt)t/H\dd$, by restricting to
$[1/L,2/L]$. The generating function for
$\sum_{\Om(n)=k}V(\log n)/n$ is
\[
 \int_0^\delta
 \frac{t^{-1+\lambda}P(z,t)}{H(1-(z/2)\exp(-bt))}\dd .
\]
Subtracting $P(z)/d$ from
$P(z,t)/(1-(z/2)\exp(-bt))$ leaves an integral holomorphic in the
same punctured sector, bounded there by
$O(|d|^{-1}\int_0^\delta t^{\Re\lambda}/(|d|+t)\dd)=O(R/|d|)$.
The term removed is $(P(z)/d)\int_{\log(1/\delta)}^\infty
\exp(-\lambda H)\,dH/H$.
The last integral equals $-\log\lambda$ plus a holomorphic function
near zero, as is seen by differentiating it. The same contour estimate
with $\tau=0$ therefore bounds the coefficients by
$O(2^{-k}\log k)$. This proves \eqref{eq:weightedlayer}.
\end{proof}

\section{A strict threshold for the next term}\label{sec:next}

The deficit in \eqref{eq:weightedlayer} at $C=C_*$ suggests a further
scale of perturbations. The critical coefficient on this scale is excluded.

\begin{theorem}\label{thm:next}
For $D\in\mathbb R$, let
\[
 \omega^{[D]}(n)=\omega_{C_*}(n)+\frac{D\log Y}{n L^2 Y},\qquad
 L=\log n,\quad Y=\log L.
\]
There exists an $X$ such that $\sum_{n\in A} \omega^{[D]}(n)<1$ for
every primitive $A\subset[X,\infty)$ if and only if $D<4b$.
\end{theorem}

\begin{proof}
For the upper bound choose $0<\alpha<2$ such that $D<2b\alpha$.
Use the same tails as in Sections~\ref{sec:two}--\ref{sec:endpoint},
with $G$ in \eqref{eq:B} replaced by the positive part of
\[
  G_\alpha(e,H)=G(e,H)-\alpha\bigl(g(H+e/2)-g(H)\bigr),
     \qquad g(u)=\log^2 u .
\]
We check the tails for all $e$. By concavity of $g$ for large arguments,
$\partial_H G_\alpha\ge G_H$.
The proof of monotonicity in $t$ in Lemma~\ref{lem:two} applies where
$G_\alpha>0$ and is immediate where $G_\alpha<0$. The positive part
is locally absolutely continuous. To check the order in $e$, set
$U=H+e/2$, $a=\log U$, $a_0=\log H$. Then
\[
  G_\alpha(e,H)=e\log(1+2H/e)
               +(a-a_0)\bigl(2H-\alpha(a+a_0)\bigr).
\]
If $\alpha(a+a_0)\le2H$, then
\[
 G_\alpha-e\,\partial_e G_\alpha
   =(a-a_0)(2H-\alpha(a+a_0))+\alpha e\,a/U\ge0 .
\]
Otherwise $e$ is exponentially large in $H$ and
$\alpha a>2H-\alpha a_0$. Hence
$\partial_e G_\alpha=\log(1+2H/e)-\alpha a/U<0$.
Thus $(G_\alpha)_+/e$ is nonincreasing for $e>0$.
This proves $2(G_\alpha(e,H))_+\ge(G_\alpha(e+1,H))_+$ for $e\ge1$,
which suffices for $C_e>0$.

Fix $\sigma=(1+\min(2,2/\alpha))/2$ and restrict the range in
\eqref{eq:range} to $L\le t^{-\sigma}$. For $e\le L/b+1$ we have
$a\le\sigma H+O(1)$, so $2H-\alpha(a+a_0)\gg_\alpha H$
for large $H$. The positive part does nothing
in this range. If $x=bet\ge H^{-4}$, then also
$a-a_0\ge H-O(\log H)$ and consequently
$G_\alpha(e+1,H)\gg_\alpha H^2$. By concavity of $g$,
\[
 \partial_H G_\alpha(e+1,H)-2\Delta_e G_\alpha(e,H)
 \ge G_H(e+1,H)-2\Delta_e G(e,H)+\alpha g'(H),
\]
where $\Delta_e$ is the forward difference. Indeed
$2(g(U+1/2)-g(U))\ge g'(U+1/2)$.
As $g'(H)=2\log H/H$, the proof of Lemma~\ref{lem:two}
gives \eqref{eq:D} with an additional $2b\alpha\log H/H$
inside the braces and with $R(x,H)$ multiplied by a positive constant
depending only on $\alpha$. The factor $\exp(-bt)$ introduces only
an $O(t)$ error in the new term. The odd-prime estimates are unchanged.
The proof of \eqref{eq:local} therefore gives the same additional
term. Integrate over $0<t\le L^{-1/\sigma}$.
The removed tail is exponentially small in $L^{1-1/\sigma}$.
The extra integral is
\[
 \frac{2b\alpha}{L^2}\left(\frac{\log Y}{Y}
                +O\left(\frac{\log Y}{Y^2}\right)\right)
\]
by $u=Lt$ as in \eqref{eq:laplace}. To justify the Taylor expansion
restrict to $|\log u|\le cY$ with $0<c<1-1/\sigma$, losing an
exponentially small quantity in $Y$ against $u\exp(-u)\,du$.
Since $2b\alpha>D$, Lemma~\ref{lem:flux} proves the upper bound.

For the converse it suffices to treat $D=4b$. Modify $U_{\beta_*}$
by adding
\[
 \int_0^\delta \exp(-Lt)t\,\frac{4b\log H-K}{H}\dd
\]
for a fixed $K>2b(1-\gamma)$. Call the resulting function $\widetilde U$.
The previous expansion and \eqref{eq:laplace} give
$\widetilde U(\log n)/n<\omega^{[4b]}(n)$ for all sufficiently large $n$.

Take $\lambda=2-z\downarrow0$ real and $R=\log(1/\lambda)$.
Retain one more term in $J_1$ from \eqref{eq:retain}.
Integrating $-2b\log H$ as well as $2bH$ over
$d\le t\le\delta$ with measure $dt/t$ gives
\[
 J_1=-\frac{2bR^2}{\lambda}
       +\frac{4bR\log R}{\lambda}+O(R/\lambda).
\]
The other terms in \eqref{eq:retain} already have errors of size
$O(R/\lambda)$ after keeping the $\lambda^{-1}\log^2\lambda$ term.
Thus
\[
 D_{\beta_*}(z)=\frac{P_o}{\lambda}
           \bigl(-4bR^2+4bR\log R+O(R)\bigr).
\]
For the added integral in $\widetilde U$, the same subtraction as for
$V$ at the end of Section~\ref{sec:layers} costs $O(R/\lambda)$ since
$(4b\log H-K)/H$ is bounded. The resulting contribution is
\[
 \frac{P(z)}d\int_{\log(1/\delta)}^\infty
       \exp(-\lambda H)\frac{4b\log H-K}{H}\,dH
 =\frac{P_o}{\lambda}\bigl(4bR^2+O(R)\bigr).
\]
Indeed one may replace the exponential by $\mathbf1_{H\le1/\lambda}$
at cost $O(R)$ in the integral, using $1-\exp(-v)\le v$ below
the cutoff and exponential decay above. The modified generating
function therefore tends to positive infinity. As in
Section~\ref{sec:sharp}, infinitely many layers violate the proposed
bound.
\end{proof}

\appendix
\section{An elementary estimate for the odd zeta factor}\label{zsec}

\begin{proof}[Proof of Lemma~\ref{zlemma}]
The function $u^{-1-t}$ is convex. The midpoint bound on intervals
of length two centered at $5,7,\ldots$ gives an upper bound on the tail
of $Z$. The trapezoid bound on intervals of length two starting at
$5,7,\ldots$ gives a lower bound. Using
$1.09<\log3<1.10$, $\log4>1.38$ and $\log5<1.61$ yields
\[
 Z_-(t):=1+\frac{x^{1.10}}3+
           \left(\frac1{2t}+\frac1{10}\right)x^{1.61}
 \le Z(t)\le
 1+\frac{x^{1.09}}3+\frac{x^{1.38}}{2t}=:Z_+(t).
\]
We include a coefficient test for the remaining two elementary
inequalities. Expand each of
\[
 2t e^{6t}(1-V(x)Z_+(t)),\qquad
 2t e^{6t}(U(x)Z_-(t)-1)
\]
as $\sum_u(A_u+B_ut)e^{ut}$, collecting equal exponents and
discarding zero terms. All bases $u$ are positive. Write $v$ for the
largest. The constant and linear coefficients vanish. For $j\ge2$ let
\[
 c_j=\sum_u (A_u u^j+j B_u u^{j-1}).
\]
The following rational bounds record the small computations. In the
last column $z^-=\min(z,0)$.
\[
\begin{array}{ccccc}
\toprule
 & v & B_v &\displaystyle\min_{2\le j\le15}
   \frac{c_j}{j5^{j-1}} &
 \displaystyle B_v+\sum_{u<v}
 \left(\frac{A_u^-u}{16}+B_u^-\right)(u/v)^{15}\\
\midrule
 V&5&3/5&>0.005&>0.003\\
 U&49/10&2/3&>0.002&>0.52\\
\bottomrule
\end{array}
\]
For clarity, in the first row start with $2t e^{6t}$. For each
coefficient $v_i=[x^i]V$ subtract
\[
 v_i e^{(6-i)t}\left(2t+\tfrac23 t e^{-1.09t}+e^{-1.38t}\right).
\]
For the second row reverse the signs, use $[x^i]U$, replace $1.09$
by $1.10$ and replace the last exponential by
$(1+t/5)e^{-1.61t}$. This gives the entries by direct substitution.
In both rows $A_v=0$. For $j\ge16$ the last column bounds
$c_j/(jv^{j-1})$ from below. Thus every coefficient from degree two on
is positive. The two inequalities follow since $U,V\ge0$ on $[0,1]$.
\end{proof}

\section{Rational estimates and location of the crossing}\label{rsec}

\begin{proof}[Proof of Lemma~\ref{rlemma}]
Termwise integration gives
\begin{align*}
 B(s)&=\frac1s-\frac{3}{10(s+1)}-\frac{7}{10(s+2)}
             +\frac{3}{10(s+3)}-\frac{3}{10(s+4)},\\
 C(s)&=\frac1s-\frac{3}{2(s+2)}+\frac1{s+3}-\frac1{2(s+4)} .
\end{align*}
After multiplication by $s-0.31r+a$, the left side of \eqref{even}
is concave in $r$. It suffices to test $1,s$.
For \eqref{odd} on $j\le s\le j+2$, $j=2,4,6,8$, use
$e^{-s/2}>1/d$ with $d=8,21,55,149$, respectively.
For $s\ge10$ drop the second term.

Here is the full polynomial check. Put $D_i(s)=\prod_{j=1}^i(s+j)$,
$D=D_5(s)$, $D'=D_5(3s/2)$ and $E=D_6(s)$.
For each row multiply the displayed expression by the indicated
factor and substitute $s=s_0+y$. The resulting polynomial has
positive coefficients. The last two columns give the degree and
the smallest coefficient, obtained by expansion.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{lcccc}
\toprule
 \text{Expression}&\text{Factor}&s_0&\deg&\min\\
\midrule
 (s-0.31+a)(A(s)+B(s+1)/2)-1&D&2&4&87/100\\
 (0.69s+a)(A(s)+sB(s+1)/2)-1&D&2&5&19/50\\
 (s+a)s(B(s)-B(s+2)/4)-1&E&1&6&1/2\\
 1-(s+0.90)G(s)&E&1&5&1/20\\
 (s+a)(A(s)+2A(3s/2)/(3d))-1&DD'&j&10&27/(8d)\\
 (s+a)A(s)-1&D&10&4&9/50\\
\bottomrule
\end{array}
\]
The penultimate row represents the four pairs $(j,d)$ above.
For example, the last row uses
\[
 D A(s)=s^4+\tfrac{72}5s^3+\tfrac{737}{10}s^2+
                   \tfrac{1611}{10}s+120.
\]
All factors cleared are positive.
\end{proof}

\begin{lemma}\label{bracket2}
Equation \eqref{cross} has its solution in $(0.78,0.90)$.
\end{lemma}
\begin{proof}
For completeness we only need a coarse enclosure. By Rosser and
Schoenfeld \cite[Theorem~5]{RS}, for $x\ge286$,
\[
 \left|\sum_{p\le x}\frac1p-\log\log x-B_1\right|
 <\frac1{2\log^2x}
\]
with an absolute constant $B_1$. Put $T=\log300$.
Partial summation gives, for $h>0$,
\[
 \left|\sum_{p>300}w_h(p)-\frac{\log(1+h/T)}h\right|
 \le \frac1{2T^2(T+h)}+\int_T^\infty\frac{du}{2u^2(u+h)^2}
 \le\frac2{3T^3}<0.004 .
\]
At $h=0.78$ the sum through $300$ exceeds $0.847$ and the main
term for the tail exceeds $0.164$. At $h=0.90$ the corresponding
upper bounds are $0.800$ and $0.163$. These inequalities follow
by summing over the $62$ primes through $300$. For a rational check,
reduce logarithms to $1\le z\le2$ by powers of two, put
$u=(z-1)/(z+1)$, and use
\[
 0\le\log z-2\sum_{j=0}^{11}\frac{u^{2j+1}}{2j+1}
 \le \frac{2u^{25}}{25(1-u^2)} .
\]
The two bounds put the prime sum on opposite sides of $1$.
\end{proof}

\section{An explicit cutoff for the ordinary sum}\label{cutoff}

We show that for every primitive $A\subset[1000,\infty)$,
\[
 \sum_{n\in A}\frac1{n\log n}
 \le\sum_{n\in A}\frac1{n(\log n-0.01)}<1 .
\]
The cutoff is sufficient. We do not assert its optimality.
We use the entrance formula of Section~\ref{firstsec} and a
finite certificate. We found the certificate by linear programming,
using nonnegative polynomial coefficients as constraints.

Keep the odd primes as before. For $v_2$ use tails $2^{-e}B_e(t)$,
where $B_0=1$, $B_e=B_{10}$ for $e>10$ and, for $1\le e\le10$,
\[
 D B_e(t)=\sum_{j=0}^{34} s_{e,j}\binom{35}{j}
 z^{35-j}(1-z)^j,\qquad z=\exp(-6t),\quad D=50000,\qquad
 s_{e,j}=\sum_{i>j}w_{e,i}.
\]
In row $e$ the pairs $i{:}w_{e,i}$ give the nonzero entries.
{\scriptsize
\[
\begin{array}{c@{\quad}l}
\toprule
1 & 1{:}418\quad 3{:}361\quad 4{:}1096\quad 9{:}2186\quad 13{:}1338\quad 14{:}1340\quad 22{:}6101\quad 23{:}3529\quad 33{:}33631\\
2 & 1{:}752\quad 3{:}906\quad 4{:}1024\quad 7{:}2822\quad 14{:}4383\quad 15{:}5087\quad 28{:}19389\quad 29{:}15637\\
3 & 1{:}1004\quad 3{:}870\quad 4{:}2119\quad 9{:}190\quad 10{:}8272\quad 24{:}12112\quad 25{:}25433\\
4 & 1{:}1172\quad 2{:}777\quad 6{:}5230\quad 7{:}2259\quad 21{:}11982\quad 22{:}28580\\
5 & 1{:}1426\quad 4{:}3045\quad 5{:}2785\quad 19{:}19113\quad 20{:}23631\\
6 & 1{:}1428\quad 3{:}3877\quad 4{:}208\quad 17{:}2741\quad 18{:}41746\\
7 & 1{:}1347\quad 2{:}3203\quad 16{:}10552\quad 17{:}34898\\
8 & 1{:}3949\quad 15{:}6489\quad 16{:}39562\\
9 & 1{:}4399\quad 15{:}32179\quad 16{:}13422\\
10 & 1{:}4068\quad 2{:}926\quad 4{:}278\quad 12{:}2520\quad 15{:}42208\\
\bottomrule
\end{array}
\]}
Each row sums to $D$. The weights mix binomial probabilities
$\Prb(\mathrm{Bin}(35,1-z)<i)$, so $B_e$ decreases continuously
from $1$ to $0$. The table gives $s_{e+1,j}\le2s_{e,j}$ for
$1\le e<10$, strictly at $j=0$. Thus the tails strictly decrease
in $e$ at each $t>0$. The coupling by one uniform variable per
prime again gives an infinite saturated chain.

Let $n=2^e m$ with $m$ odd, and put $l=\log m$. As in
\eqref{entrance}, the probability of visiting $n$, multiplied by $n$,
is bounded below by
\[
 I_e(l)=\int_0^\infty \exp(-lt)V(\exp(-t))
 \bigl[-B'_e(t)+l(B_e(t)-B_{e+1}(t)/2)\bigr]\,dt.
\]
Indeed the entrance through $2$ gives the derivative term.
For the odd entrances we used $\sum_{p^j\Vert m}j\log p/(1-p^{-1-t})\ge l$.
Both terms inside the brackets are nonnegative.
It suffices to consider $0\le e\le10$, since $I_e=I_{10}$ thereafter.
As $\log1000>6.90$ and $0.693<\log2<0.694$, it suffices to check
\[
 (l+0.693e-0.01)I_e(l)>1,\qquad
 1000l\ge m_e:=\max(6900-694e,0).
\]

Here are details of the integer calculation. Write
$DB_e=\sum_{j=0}^{35}c_{e,j}z^j$, and
$(v_0,\ldots,v_4)=(10,-3,-7,3,-3)$. Set $y=1000l$.
For $0\le j\le35$, $0\le i\le4$ and $r=6j+i>0$ put
\[
 u_r=v_i(rc_{e+1,j}-2i c_{e,j}).
\]
Then $20D I_e(l)=\sum_r u_r/(l+r)$.
To see this, integrate each exponential and replace $l/(l+r)$ by
$1-r/(l+r)$. The constant parts sum to zero because $\sum_i v_i=0$.
For $e=0$ the term $r=0$ contributes only to this cancellation,
and for $e>0$ its coefficient vanishes.
Put $Q(y)=\prod_r(y+1000r)$ over the $179$ indicated positive indices.
For each $e$ the polynomial
\[
 \left[(y+693e-10)\sum_r u_r\,\frac{Q(y)}{y+1000r}-20D Q(y)
 \right]_{y=m_e+x}
\]
has degree $178$ with all $179$ coefficients strictly positive.
For reproducibility, start with $(f,g)=(-20D,1)$ and for each $r$
update simultaneously, with $y=m_e+x$,
\[
 (f,g)\longleftarrow
 \big((y+1000r)f+u_r(y+693e-10)g,\ (y+1000r)g\big).
\]
The final $f$ is the displayed polynomial. This proves the required
strict bound on every single visit. Summation over $A$ proves the result.

\medskip
\noindent\textit{Verification.}
The accompanying file \texttt{checks/verify.py} checks the finite inequalities
in Appendices~\ref{zsec}--\ref{cutoff} using rational arithmetic in the Python
standard library. The separate script \texttt{checks/check\_cutoff.py} reads the coefficients
from the source of this paper and checks the table independently.

\section{Brackets for powers and example shifts}\label{cert}
The Python files in this appendix use only the standard library.
They check finite inequalities. The reductions to those inequalities are
given in the text.

\paragraph{Pure ranks (\texttt{checks/ranks.py}).}
For $B_i=\sum_{p\in\PP}p^{-is}$ the first three masses are
$B_1$, $(B_1^2+B_2)/2$, and $(B_1^3+3B_1B_2+2B_3)/6$.
For all primes compute $B_i$ by
$\sum_{j\ge1}\mu(j)\log\zeta(ijs)/j$.
After $j=14$ the error is at most $3/(15\cdot2^{14})$ by the integral test.
For $r>1$ the sum of $n^{-r}$ from $N=32$ inclusive is between
\[
 N^{-r}\left(\frac{N}{r-1}+\frac12\right)\quad\text{and}\quad
 N^{-r}\left(\frac{N}{r-1}+\frac12+\frac{r}{8N}\right)
\]
by the trapezoid remainder. Powers are enclosed by exact integer comparisons.
For $1\le z\le2$ put $a=(z-1)/(z+1)$. The log series through degree 23 in $a$
has remainder between zero and $2a^{25}/(25(1-a^2))$. Larger arguments are
reduced by powers of two. The resulting brackets prove the signs in
\eqref{brackets}.

\paragraph{Examples (\texttt{checks/examples.py}).}
With $v=hu$ in \eqref{lap}, the signed quantity to bound is
\[
 h(\ww(\cL_2)-\PiS)
 =\int_0^\infty e^{-v}\big(P_2(s+v/h)-P_1(s+v/h)\big)\,dv .
\]
The script uses interval arithmetic. In the M\"obius inversion it keeps
the terms with argument $j(s+v/h)$ for $j\le24$. It uses
Euler--Maclaurin at $32$ with the fourth Bernoulli remainder.
Logarithms and exponentials use correctly rounded decimal arithmetic
widened to adjacent values. The omitted integral beyond 22 is bounded
by $e^{-22}/(s-1)$.
On each double step of Simpson's rule with step size $1/20$, a term
$e^{-av}$ has relative excess $x(2+\cosh x)/(3\sinh x)-1$ for $x=a/20$.
It lies in $[0,x^4/180]$ by comparing coefficients after multiplication
by $3\sinh x$. The absolute error for the difference is therefore at most
\[
 \frac1{180\cdot20^4}\int_1^\infty
 u^{-s}(1+\log u/h)^3\,du .
\]
Indeed the two ranks are disjoint, $a=1+\log n/h$, and the displayed
integrand decreases for $sh\ge3$ as holds in all examples.

\section*{Formal verification}
\phantomsection\addcontentsline{toc}{section}{Formal verification}
The Lean 4 proofs cover the sharp support inequality and shifted
criterion for $k\ge2$, the obstruction below $1/k$ for all $k$, and
the ordinary cutoff criterion for $s>1$. They also cover the whole-layer
classification including ties, the restricted ranks, the crossings and
the periodic asymptotic. The small-prime estimates have integer certificates
checked by kernel reduction. At $s=1$ the formal results include the
translated supremum and stability, the correction constants and the layer
expansions.

Theorem~\ref{family} combines these statements. The passage from the
supremum at $s=1$ to cutoffs, the finite equality condition, the
continuity and strict increase of $H$, the graph algorithm, the curve
bounds and the expansion at $\tau$ are given in prose.
The formal crossing criterion compares pure layer sums directly.
The decimal brackets are separate numerical checks.
The \href{https://github.com/yankaled/primitive-sets/tree/v1.0.0}{companion repository (v1.0.0)}
contains the Lean proofs, certificates, \texttt{checks/} scripts and a guide to the formal statements.

\section*{AI acknowledgment}
\phantomsection\addcontentsline{toc}{section}{AI acknowledgment}
This work was developed with assistance from OpenAI Codex. The system
helped develop the mathematical arguments, draft the manuscript, write
the Lean proofs, implement the numerical checks and review the results.

\end{document}